\documentclass[11pt]{amsart}
\IfFileExists{lmodern.sty}{\usepackage[T1]{fontenc}\usepackage{lmodern}}{}
\usepackage{amsmath,amssymb,amsthm,array}
\usepackage[hidelinks]{hyperref}
\IfFileExists{geometry.sty}{\usepackage[letterpaper,left=0.75in,right=0.75in,top=0.7in,bottom=0.8in]{geometry}}{\setlength{\textwidth}{7in}\setlength{\textheight}{9.4in}\setlength{\oddsidemargin}{-0.25in}\setlength{\evensidemargin}{-0.25in}\setlength{\topmargin}{-0.5in}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}\newtheorem*{remark}{Remark}
\author{Frank Vega}
\address{Information Physics Institute, 840 W 67th St, Hialeah, FL 33012, USA}
\email{vega.frank@gmail.com}
\title{UGC + MIM Approximation $\Rightarrow$ $\mathrm{RP}=\mathrm{NP}$ $\Rightarrow$ $\mathrm{NP}\subseteq\mathrm{BQP}$}
\date{December 24, 2026}\dedicatory{Dedicated to Juan Carlos}

\begin{document}

\maketitle

\begin{abstract}
We study the implication UGC + MIM approximation $\Rightarrow$ $\mathrm{RP}=\mathrm{NP}$ $\Rightarrow$ $\mathrm{NP}\subseteq\mathrm{BQP}$ for the maximum induced matching problem (MIM) on $d$-regular graphs. A reduction from the maximum independent set problem on graphs of maximum degree $k$ to MIM on $d$-regular graphs with $d\ge2k+1$ gives the following. Under the Unique Games Conjecture, there is $c_1>0$ such that, for all large $d$, a randomized polynomial-time approximation of MIM within $c_1d/\log^2d$ with success probability at least $2/3$ implies $\mathrm{RP}=\mathrm{NP}$, and hence $\mathrm{NP}\subseteq\mathrm{BQP}$. Without the conjecture, polynomial-time approximations within $d/2^{C\sqrt{\log d}}$ and $c_0d/\log^2d$, for suitable constants $C,c_0>0$ and all large $d$, imply $\mathrm{P}=\mathrm{NP}$ and $\mathrm{RP}=\mathrm{NP}$, respectively. Let $d\ge4096$, $D=2d-2$ and $\Psi(D)=(D^2+1)/((D+1)\log^2D)$. We give a polynomial-time algorithm that makes at most $2n$ calls of a factor-$\rho$ approximation of the minimum weighted edge dominating set problem on a graph with $n$ vertices and returns an induced matching within the factor $193d^2/(144(2d-1))\approx0.670\,d$ of the maximum on every input, and within $9\Psi(D)$ under two coverage conditions checked in polynomial time. It also computes an upper bound on the maximum; when a polynomial-time test on this bound passes, the factor is at most $\Psi(D)/\mathrm e$ on every run, and the test passes on a polynomially recognizable class $\mathcal C_d$. For every fixed $d\ge4096$, approximating MIM within $d/(\mathrm e\log^2d)$ is UG-hard under randomized reductions, and for every fixed $d\ge\lceil\mathrm e^{64}\rceil$ this holds even on $\mathcal C_d$. Hence, with $k=1/\mathrm e$, under the Unique Games Conjecture and $\mathrm{NP}\ne\mathrm{RP}$, approximating MIM on $\mathcal C_d$ within $k\,\Psi(D)$ is not UG-hard, while approximating it within $k\,d/\log^2d$ is UG-hard. On a smaller recognizable class, the factor $\Psi(D)/(2\mathrm e)$ is reached in polynomial time, while approximating MIM within $(1-2/\lfloor\log d\rfloor)\Psi(D)/(2\mathrm e)$ is UG-hard for every fixed $d\ge\lceil\mathrm e^{64}\rceil$. Computing, for the whole graph, a fractional matching of low quadratic cost that carries a constant fraction of the maximum would imply $\mathrm{NP}=\mathrm{RP}$. Finally, we characterize the edge dominating sets of the triangle graph of a graph and show that, with a large weight on the original edges, the minimum weight of an edge dominating set of the triangle graph of the line graph of $G$ is $(|E|-\operatorname{mim}(G))/D$, which is approximated within $D(D+1)/(D^2+1)$ in polynomial time. A Lean~4 formalization verifies the results on triangle graphs and derives the hardness implications from their hypotheses.
\end{abstract}

\section{Introduction}\label{sec:intro}
Two edges of a graph are \emph{touching} if they have a common endpoint. An \emph{induced matching} is a set of edges such that no two of them are touching and no edge of the graph touches two of them, and the \emph{maximum induced matching} problem (MIM) asks for an induced matching of largest size. This paper studies MIM on $d$-regular graphs.

A \emph{$2$-packing} of a graph is a set of vertices whose closed neighborhoods are pairwise disjoint; the induced matchings of a graph are exactly the $2$-packings of its line graph (Lemma~\ref{lem:line}), and the line graph of a $d$-regular graph is $(2d-2)$-regular. The paper therefore studies the minimum edge dominating set of the \emph{triangle graph} of a regular graph and relates it to $2$-packings, and then applies the results to the line graph. The contributions are the following.
\begin{enumerate}
\item A characterization of the edge dominating sets of the triangle graph by three conditions on their endpoints (Theorem~\ref{thm:char}).
\item Matching lower and upper bounds for the weight of an edge dominating set in terms of independent sets (Theorems~\ref{thm:lower} and~\ref{thm:upper}).
\item The exact minimum weight $(n-\rho)/D$ for $D$-regular graphs, and the ratio $\frac{D(D+1)}{D^2+1}$ of the edge dominating set built from a maximal $2$-packing (Theorem~\ref{thm:regular}).
\item For a $d$-regular graph $G$, the minimum weight $(|E|-\operatorname{mim}(G))/(2d-2)$ of an edge dominating set of the triangle graph of the line graph, and the same ratio for maximal induced matchings (Theorem~\ref{thm:induced}).
\item The main theorem (Theorem~\ref{thm:main}): for every $c>0$ and all sufficiently large $d$, this ratio is at most $2$ and at most $c\,D/\log^2D$.
\item A polynomial-time $\rho$-approximation of the minimum weight of an edge dominating set of the triangle graph of the line graph for every guarantee $\rho$ (Theorem~\ref{thm:approx}). The edge dominating set built from the empty induced matching is already within the factor $(D+1)/D$ of the minimum weight, so this approximation gives by itself no lower bound on the size of an induced matching (Remark after Theorem~\ref{thm:approx}). \item For $d\ge4096$ and $D=2d-2$, a polynomial-time algorithm with at most $2n$ calls of a $\rho$-approximation of the minimum weighted edge dominating set problem (Section~\ref{sec:edstomim}). On a $d$-regular graph $G$ with $n$ vertices, its induced matching is within the factor $193d^2/(144(2d-1))$ of the maximum on every input (Theorem~\ref{thm:outside}). With $\Psi(D)=(D^2+1)/((D+1)\log^2D)$ and the computed coverage $\mu$, it has at least $\mu\operatorname{mim}(G)/(16\rho\,\Psi(D))$ edges with probability at least $2/3$ (Theorem~\ref{thm:polymim}), and it is within $9\Psi(D)$ on every run under two coverage conditions (Theorem~\ref{thm:threshold}). It also computes an upper bound $U$ on the maximum; when a polynomial-time test on $U$ passes, the factor is below $\Psi(D)/(8\mathrm e)$ on every run, and the test passes when every connected component passes a spectral test or is solved exactly by a dynamic program along a path (Theorem~\ref{thm:threshold} and Proposition~\ref{prop:pathexact}). With a further test on the bound, the factor is below $\Psi(D)/\mathrm e$ on a polynomially recognizable class $\mathcal C_d$ and on more inputs (Theorem~\ref{thm:joint} and Proposition~\ref{prop:jointfinal}). Computing a fractional matching of low quadratic cost that carries a constant fraction of the maximum would imply $\mathrm{NP}=\mathrm{RP}$ (Theorem~\ref{thm:witness}). For every fixed $d\ge4096$, approximating MIM within $\Psi(D)/(8\mathrm e)$, and hence within $d/(13\log^2d)$, is UG-hard under randomized reductions (Theorem~\ref{thm:psihard} and Corollary~\ref{cor:factor}), and so is approximating it within $d/(\mathrm e\log^2d)$ (Corollary~\ref{cor:all4096}); for every fixed $d\ge\lceil\mathrm e^{64}\rceil$ this holds even on $\mathcal C_d$ (Theorem~\ref{thm:joint}). On a smaller recognizable class, $\Psi(D)/(2\mathrm e)$ is reached in polynomial time and $(1-2/\lfloor\log d\rfloor)\Psi(D)/(2\mathrm e)$ is UG-hard for every fixed $d\ge\lceil\mathrm e^{64}\rceil$ (Theorem~\ref{thm:near}).
\item A reduction of the maximum independent set problem on graphs of maximum degree at most $k$ to MIM on $d$-regular graphs with $d\ge2k+1$ that loses a factor $2$ (Theorem~\ref{thm:reduction}), and, with the hardness results of Trevisan~\cite{Trevisan2001} and of Bhangale and Khot~\cite{BhangaleKhot2022}, the hardness of approximating MIM on $d$-regular graphs within $d/2^{C\sqrt{\log d}}$ unless $\mathrm{P}=\mathrm{NP}$ and within $c_0\,d/\log^2d$ unless $\mathrm{RP}=\mathrm{NP}$ (Theorem~\ref{thm:main}(3)). The second factor is larger for all sufficiently large $d$, since $2^{C\sqrt{\log d}}/\log^2d\to\infty$, and its conclusion is $\mathrm{RP}=\mathrm{NP}$ because the reduction of Bhangale and Khot is randomized. The factor $2$ lost by the reduction is absorbed into $C=A+1$ and $c_0=a/6$, where $A$ and $a$ are the constants of Trevisan and of Bhangale and Khot. The second range also follows from the Unique Games Conjecture, proved by OpenAI~\cite{OpenAI2026UGC,Moshkovitz2026}, and the UG-hardness result of Austrin, Khot and Safra~\cite{AustrinKhotSafra2011}, also for randomized algorithms that return such an approximation with probability at least $2/3$ (Proposition~\ref{prop:ugc}). Since $\mathrm{RP}\subseteq\mathrm{BPP}\subseteq\mathrm{BQP}$~\cite{Gill1977,BernsteinVazirani1997}, an approximation within the second range also implies $\mathrm{NP}\subseteq\mathrm{BQP}$.
\item A Lean~4 formalization of the results on triangle graphs, induced matchings and guarantees, of the main theorem and of Proposition~\ref{prop:ugc}, with the reduction, the cited hardness results and the Unique Games Conjecture as hypotheses; Section~\ref{sec:edstomim} is not formalized (Section~\ref{sec:lean}).
\end{enumerate}

\section{State of the art}\label{sec:art}
\paragraph{Induced matchings.} Induced matchings were introduced by Stockmeyer and Vazirani, who proved that deciding whether a graph has an induced matching of a given size is NP-complete~\cite{StockmeyerVazirani1982}. Duckworth, Manlove and Zito gave an approximation algorithm with asymptotic performance ratio $d-1$ for MIM on $d$-regular graphs, for each $d\ge3$, and proved that MIM is APX-complete on $d$-regular graphs for each $d\ge3$~\cite{DuckworthManloveZito2005}. Zito showed that the largest induced matchings of a regular graph of degree $d$ can be approximated with a performance ratio less than $d$~\cite{Zito1999}.

\paragraph{Edge dominating sets.} The minimum edge dominating set problem is NP-hard, already on planar and on bipartite graphs of maximum degree $3$, and it is equivalent to the minimum maximal matching problem~\cite{YannakakisGavril1980}; every maximal matching is therefore a $2$-approximation. A $2$-approximation also exists for the weighted problem~\cite{FujitoNagamochi2002}. Approximating the problem within a factor smaller than $7/6$ is NP-hard~\cite{ChlebikChlebikova2006}.

\paragraph{Hardness of approximation.} Trevisan proved that the maximum independent set problem on graphs of maximum degree at most $k$ is hard to approximate within a factor $k/2^{O(\sqrt{\log k})}$ unless $\mathrm{P}=\mathrm{NP}$~\cite{Trevisan2001}. The Unique Games Conjecture (UGC) was formulated by Khot~\cite{Khot2002}, and it was proved by OpenAI, whose proof was released on October~6, 2026~\cite{OpenAI2026UGC,Moshkovitz2026}. Austrin, Khot and Safra proved that it is UG-hard, under randomized reductions, to approximate the independent set problem in a degree-$d$ graph within a factor $\Omega(d/\log^2d)$~\cite{AustrinKhotSafra2011}, and Bhangale and Khot proved that this factor is NP-hard under randomized reductions, for all sufficiently large constants $d$~\cite{BhangaleKhot2022}. Ko proved that $\mathrm{NP}\subseteq\mathrm{BPP}$ implies $\mathrm{NP}=\mathrm{RP}$~\cite{Ko1982}. Chalermsook, Laekhanukit and Nanongkai proved that, for every constant $\varepsilon>0$ and every sufficiently large $d\le\operatorname{polylog}n$, approximating MIM on $d$-regular graphs within a factor $d^{1/2-\varepsilon}$ is hard unless $\mathrm{NP}\subseteq\mathrm{ZPTIME}(n^{\operatorname{polylog}n})$~\cite{ChalermsookLaekhanukitNanongkai2013}. The classes $\mathrm{RP}$ and $\mathrm{BPP}$ were introduced by Gill, and $\mathrm{RP}\subseteq\mathrm{BPP}$ follows from their definitions~\cite{Gill1977}; Bernstein and Vazirani proved that $\mathrm{BPP}\subseteq\mathrm{BQP}$~\cite{BernsteinVazirani1997}.

\paragraph{Formal verification.} The formalization uses the Lean~4 theorem prover~\cite{deMoura2021} and its mathematical library Mathlib~\cite{Mathlib2020}.

\section{Definitions}\label{sec:defs}
Let $G=(V,E)$ be a finite graph in which every edge $e$ is written once as $(u,v)$ with $u$ first; write $R(u,v)$ for the written edges. The \emph{degree} $\deg(x)$ is the number of edges $e$ with $x$ as an endpoint. Two vertices $u,v$ are \emph{adjacent} if $(u,v)$ or $(v,u)$ is written.

The \emph{triangle graph} $H_M(G)$ has the vertices $x$ for $x\in V$ and one new vertex $w_e$ for each edge $e$ of $G$. For every edge $e=(u,v)$ it has the following edges.
\begin{itemize}
\item The edge $u - v$ of weight $M$ (a \emph{border}).
\item The edge $u - w_e$ of weight $1/\deg(v)$ (a \emph{left edge}).
\item The edge $w_e - v$ of weight $1/\deg(u)$ (a \emph{right edge}).
\end{itemize}
Every edge $e=(u,v)$ gives the triangle on $u$, $w_e$ and $v$. A set $F$ of edges of $H_M(G)$ is an \emph{edge dominating set} if every edge of $H_M(G)$ shares an endpoint with an edge of $F$. Let $V(F)$ be the set of endpoints of the edges of $F$ and let $w(F)$ be the sum of the weights of the edges of $F$.

\section{The edge dominating sets}\label{sec:main}
\begin{theorem}[Characterization]\label{thm:char}
Let $F$ be a set of edges of $H_M(G)$.
\begin{enumerate}
\item $F$ is an edge dominating set if and only if the following three conditions hold.
\begin{enumerate}
\item For every edge $e=(u,v)$, $u\in V(F)$ or $v\in V(F)$.
\item For every edge $e=(u,v)$, $u\in V(F)$ or $w_e\in V(F)$.
\item For every edge $e=(u,v)$, $w_e\in V(F)$ or $v\in V(F)$.
\end{enumerate}
\item If $F$ is an edge dominating set, then for every edge $e=(u,v)$ of $G$:
\begin{enumerate}
\item $u\in V(F)$ or $v\in V(F)$;
\item if $u\notin V(F)$, the right edge $w_e - v$ is in $F$;
\item if $v\notin V(F)$, the left edge $u - w_e$ is in $F$.
\end{enumerate}
\end{enumerate}
\end{theorem}

\begin{proof}
(1) An edge of $H_M(G)$ shares an endpoint with an edge of $F$ if and only if one of its endpoints is in $V(F)$. The border $u - v$ of $e=(u,v)$ gives (a), the left edge $u - w_e$ gives (b) and the right edge $w_e - v$ gives (c).

(2) Let $F$ be an edge dominating set. (a) is condition (a) of (1). (b) Let $u\notin V(F)$. Condition (b) of (1) gives $w_e\in V(F)$, so some edge of $F$ has the endpoint $w_e$. The edges of $H_M(G)$ with the endpoint $w_e$ are the left edge $u - w_e$ and the right edge $w_e - v$ of $e$. The left edge has the endpoint $u\notin V(F)$, so it is not in $F$, and therefore the right edge is in $F$. (c) is symmetric: for $v\notin V(F)$, condition (c) of (1) gives $w_e\in V(F)$, the right edge $w_e - v$ is not in $F$, so the left edge is.
\end{proof}

Let $I(F)$ be the set of vertices of $G$ that are not in $V(F)$. By Theorem~\ref{thm:char}(2)(a), no edge of $G$ has both endpoints in $I(F)$.

\section{The weight of an edge dominating set}\label{sec:cost}
Let $c(u)=1/\max\{\deg(y): y \text{ adjacent to } u\}$ for a vertex $u$ with a neighbor. For a set $I$ of vertices of $G$ let
\[
\operatorname{pay}(I)=\sum_{e=(u,v),\,u\in I}\frac1{\deg(u)}+\sum_{e=(u,v),\,v\in I}\frac1{\deg(v)},
\]
let $\operatorname{rest}(I)$ be the set of vertices of positive degree that are not in $I$ and not adjacent to a vertex of $I$, and let
\[
\operatorname{cost}(I)=\operatorname{pay}(I)+\sum_{u\in\operatorname{rest}(I)}c(u).
\]

\begin{theorem}\label{thm:basic}
Let $F_0$ be the set of all left edges and all right edges.
\begin{enumerate}
\item $F_0$ is an edge dominating set.
\item If $M\ge 0$ and $F$ contains a border then $w(F)\ge M$.
\item If $w(F_0)<M$ and $F$ is an edge dominating set with $w(F)\le w(F_0)$, then $F$ contains no border.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) The left edge $u - w_e$ of $e=(u,v)$ shares $u$ with the border $u - v$ and with itself, and the right edge $w_e - v$ shares $w_e$ with the left edge $u - w_e$ and with itself. (2) The weights are non-negative, so $w(F)$ is at least the weight $M$ of one of its edges. (3) A border in $F$ would give $w(F)\ge M>w(F_0)\ge w(F)$ by (2); $M\ge 0$ because $w(F_0)\ge 0$ and $w(F_0)<M$.
\end{proof}

\begin{theorem}\label{thm:lower}
Let $M\ge 0$ and let $F$ be an edge dominating set that contains no border. Then there is a set $I$ of vertices of $G$ such that no edge of $G$ has both endpoints in $I$ and $w(F)\ge\operatorname{cost}(I)$.
\end{theorem}

\begin{proof}
Let $I=I(F)$. No edge of $G$ has both endpoints in $I$ by Theorem~\ref{thm:char}(2)(a). Every edge of $F$ is a left or right edge; call the endpoint of $G$ on which it ends in $V$ its \emph{target} and the other endpoint of $e$ its \emph{partner}; the weight of the edge is $1/\deg$ of the partner, and the target and the partner are adjacent. Assign to the edges of $F$ the following roles. For an edge $e=(u,v)$ with $u\in I$ the right edge of $e$ is in $F$ by Theorem~\ref{thm:char}(2)(b), its partner is $u$, and its weight is $1/\deg(u)$; for $v\in I$ the left edge of $e$ is in $F$ by (2)(c), with partner $v$ and weight $1/\deg(v)$. These are different edges of $F$ for different pairs (edge, side). For $u\in\operatorname{rest}(I)$, the vertex $u$ is not in $I$, so $u\in V(F)$; some edge of $F$ has the target $u$, and its partner is adjacent to $u$, hence not in $I$, so this edge is none of the edges of the first kind. Its weight is $1/\deg$ of a neighbor of $u$, which is at least $c(u)$, and different vertices $u$ give different edges because the edge has the target $u$. The weights are non-negative, so $w(F)$ is at least the sum over the edges used, which is $\operatorname{pay}(I)+\sum_{u\in\operatorname{rest}(I)}c(u)$.
\end{proof}

\begin{theorem}\label{thm:upper}
Let $M\ge 0$ and let $I$ be a set of vertices of $G$ such that no edge of $G$ has both endpoints in $I$. Then there is an edge dominating set $F$ without borders with $w(F)\le\operatorname{cost}(I)$.
\end{theorem}

\begin{proof}
Let $F$ consist of the right edge of every edge $e=(u,v)$ with $u\in I$, the left edge of every edge $e=(u,v)$ with $v\in I$, and, for every $u\in\operatorname{rest}(I)$, an edge on which $u$ is the target whose partner is a neighbor of $u$ of largest degree, of weight $c(u)$. The weights add up to at most $\operatorname{pay}(I)+\sum_{u\in\operatorname{rest}(I)}c(u)$ since the weights are non-negative. Every vertex $u\notin I$ of positive degree is an endpoint of $F$: if $u$ is adjacent to $y\in I$, the edge of $G$ between them gives an edge of the first two kinds with target $u$; otherwise $u\in\operatorname{rest}(I)$. A border $u - v$ has an endpoint outside $I$, because no edge of $G$ has both endpoints in $I$, and this endpoint has positive degree. A left edge $u - w_e$ shares $u$ with $F$ if $u\notin I$, and shares $w_e$ with the right edge of $e$ if $u\in I$. A right edge $w_e - v$ shares $v$ with $F$ if $v\notin I$ and $w_e$ with the left edge of $e$ if $v\in I$.
\end{proof}

\begin{theorem}\label{thm:pay}
If $G$ has no loops, then $\operatorname{pay}(I)$ is the number of vertices of $I$ of positive degree.
\end{theorem}

\begin{proof}
A vertex $x\in I$ is the first endpoint of some edges and the second endpoint of others, and since there are no loops $\deg(x)$ is the sum of these two numbers. So $x$ contributes $\deg(x)\cdot\frac1{\deg(x)}=1$ if $\deg(x)>0$, and nothing otherwise.
\end{proof}

\section{Correctness for regular graphs}\label{sec:regular}
Let $D\ge1$. A graph $G$ is \emph{$D$-regular} if it has no loops, no two written edges on the same pair of vertices, and every vertex has degree $D$. Let $n$ be its number of vertices. For a vertex $x$ let $N(x)$ be the set of its neighbors and $N[x]=N(x)\cup\{x\}$, so that $|N(x)|=D$ and $|N[x]|=D+1$; for a set $I$ of vertices let $N(I)=\bigcup_{x\in I}N(x)$. A \emph{$2$-packing} is a set $J$ of vertices such that the sets $N[x]$, $x\in J$, are pairwise disjoint. A $2$-packing is \emph{maximal} if no vertex can be added to it, and $\rho=\rho(G)$ is the largest size of a $2$-packing. Throughout this section $M\ge0$ and $w(F_0)<M$, where $F_0$ is as in Theorem~\ref{thm:basic}. For a $2$-packing $J$, $F(J)$ is the set $F$ of Theorem~\ref{thm:upper} for $I=J$: it consists of the right edge of every edge $e=(u,v)$ with $u\in J$, the left edge of every edge $e=(u,v)$ with $v\in J$, and, for every vertex $u$ outside $J\cup N(J)$, one edge $u-w_e$ or $w_e-v$ attached to $u$.

\begin{lemma}\label{lem:cost-regular}
Let $G$ be $D$-regular and let $I$ be a set of vertices such that no edge of $G$ has both endpoints in $I$. Then $D\operatorname{cost}(I)=n+(D-1)|I|-|N(I)|$. If $J$ is a $2$-packing, then $J$ is independent, $D\operatorname{cost}(J)=n-|J|$ and $(D+1)|J|\le n$. If $I$ is independent, there is a $2$-packing $J$ with $\operatorname{cost}(J)\le\operatorname{cost}(I)$.
\end{lemma}

\begin{proof}
Every vertex has degree $D$, so $\operatorname{pay}(I)=|I|$ by Theorem~\ref{thm:pay} and $c(u)=1/D$ for every vertex $u$. Since $I$ is independent, $\operatorname{rest}(I)$ is the set of vertices outside $I\cup N(I)$, so $|\operatorname{rest}(I)|=n-|I|-|N(I)|$ and $D\operatorname{cost}(I)=D|I|+n-|I|-|N(I)|$. If $x,y\in J$ were adjacent then $y\in N[x]\cap N[y]$, which is excluded, so $J$ is independent. The sets $N(x)$, $x\in J$, are pairwise disjoint and have $D$ elements, so $|N(J)|=D|J|$ and $D\operatorname{cost}(J)=n-|J|$; the sets $J$ and $N(J)$ are disjoint, so $(D+1)|J|\le n$. For the last statement we argue by induction on $|I|$. If $I$ is a $2$-packing, take $J=I$. Otherwise there are $x\ne y$ in $I$ and a vertex $z\in N[x]\cap N[y]$; as $I$ is independent, $z\in N(x)\cap N(y)$. For $I'=I\setminus\{x\}$ we have $N(I)\subseteq N(I')\cup(N(x)\setminus\{z\})$, so $|N(I)|\le|N(I')|+D-1$, and
\[
D\operatorname{cost}(I')=n+(D-1)(|I|-1)-|N(I')|\le n+(D-1)|I|-|N(I)|=D\operatorname{cost}(I).
\]
The set $I'$ is independent and smaller than $I$, and the induction hypothesis gives a $2$-packing $J$ with $\operatorname{cost}(J)\le\operatorname{cost}(I')\le\operatorname{cost}(I)$.
\end{proof}

\begin{theorem}\label{thm:regular}
Let $G$ be a $D$-regular graph with $n$ vertices.
\begin{enumerate}
\item The minimum weight of an edge dominating set of $H_M(G)$ is $(n-\rho)/D$, which is at least $n/(D+1)$.
\item For every $2$-packing $J$ and every $c\ge1$ with $\rho\le c|J|$, the set $F(J)$ is an edge dominating set of weight at most $\frac{D+1-1/c}{D}$ times the minimum.
\item If $J$ is a maximal $2$-packing, then $F(J)$ is an edge dominating set of weight at most $\frac{D(D+1)}{D^2+1}$ times the minimum.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Let $F$ be an edge dominating set without borders. Theorem~\ref{thm:lower} gives an independent set $I$ with $\operatorname{cost}(I)\le w(F)$, and Lemma~\ref{lem:cost-regular} gives a $2$-packing $J$ with $\operatorname{cost}(J)\le\operatorname{cost}(I)$ and $D\operatorname{cost}(J)=n-|J|\ge n-\rho$, so $w(F)\ge(n-\rho)/D$. The set $F_0$ is an edge dominating set without borders, so $w(F_0)\ge(n-\rho)/D$; if $F$ contains a border, then $w(F)\ge M>w(F_0)\ge(n-\rho)/D$ by Theorem~\ref{thm:basic}(2). For the upper bound let $|J|=\rho$; Theorem~\ref{thm:upper} gives an edge dominating set without borders of weight at most $\operatorname{cost}(J)=(n-\rho)/D$. Finally $(D+1)\rho\le n$ by Lemma~\ref{lem:cost-regular}, so $(n-\rho)/D\ge n/(D+1)$ because $(D+1)(n-\rho)-Dn=n-(D+1)\rho\ge0$.

(2) By Theorem~\ref{thm:upper} and Lemma~\ref{lem:cost-regular}, $F(J)$ has weight at most $\operatorname{cost}(J)=(n-|J|)/D\le(n-a\rho)/D$ with $a=1/c\le1$, and
\[
\frac{D+1-a}{D}\cdot\frac{n-\rho}{D}-\frac{n-a\rho}{D}=\frac{(1-a)\bigl(n-(D+1)\rho\bigr)}{D^2}\ge0,
\]
so (1) gives the ratio.

(3) A vertex outside a maximal $2$-packing $J$ is at distance at most two from a vertex of $J$, and at most $1+D+D(D-1)=D^2+1$ vertices are at distance at most two from a given vertex, so $n\le(D^2+1)|J|$. Hence $w(F(J))\le(n-|J|)/D\le\frac{D}{D^2+1}n$, and by (1) the minimum weight is at least $\frac{n}{D+1}$, which gives the ratio $\frac{D(D+1)}{D^2+1}$.
\end{proof}

\section{Induced matchings of regular graphs}\label{sec:induced}
Let $d\ge2$ and let $G$ be a $d$-regular graph, and let $E$ be its set of edges. Two different edges are \emph{touching} if they have a common endpoint. A set $J\subseteq E$ is an \emph{induced matching} if for all different $e,f\in J$ the edges $e$ and $f$ are not touching and no edge $g$ of $G$ touches both $e$ and $f$; it is \emph{maximal} if no edge can be added to it, and $\operatorname{mim}(G)$ is the largest size of an induced matching. The \emph{line graph} $L(G)$ has the vertex set $E$, and two vertices are adjacent if the corresponding edges are touching; each of its edges is written once, in the order given by a fixed numbering of $E$.

\begin{lemma}\label{lem:line}
Let $G$ be a $d$-regular graph with $d\ge2$. Then $L(G)$ is $(2d-2)$-regular, the $2$-packings of $L(G)$ are exactly the induced matchings of $G$, the maximal $2$-packings of $L(G)$ are exactly the maximal induced matchings of $G$, and $\rho(L(G))=\operatorname{mim}(G)$.
\end{lemma}

\begin{proof}
Let $e=a-b$ be an edge. The edges touching $e$ are the edges at $a$ and at $b$ other than $e$. There are $d$ edges at $a$ and $d$ at $b$, and the only edge at both $a$ and $b$ is $e$, because $G$ has no loops and no two written edges on the pair $\{a,b\}$. So $e$ is touched by $d+d-1-1=2d-2$ edges, and $L(G)$ has no loops and no two written edges on the same pair of vertices. For different edges $e,f$ the closed neighborhoods of $e$ and $f$ in $L(G)$ are disjoint if and only if $e$ does not touch $f$ and no edge touches both $e$ and $f$: a common element of the two closed neighborhoods is $e$ (which then touches $f$), $f$ (which then touches $e$), or an edge touching both. This gives the statements on $2$-packings, maximal $2$-packings and $\rho$.
\end{proof}

\begin{theorem}\label{thm:induced}
Let $G$ be a $d$-regular graph with $d\ge2$ and edge set $E$, let $D=2d-2$, and apply Theorem~\ref{thm:regular} to $L(G)$, and let $M\ge0$ with $w(F_0)<M$ for the triangle graph $H_M(L(G))$.
\begin{enumerate}
\item The minimum weight of an edge dominating set of $H_M(L(G))$ is $(|E|-\operatorname{mim}(G))/D$, which is at least $|E|/(D+1)$.
\item For every induced matching $J$ and every $c\ge1$ with $\operatorname{mim}(G)\le c|J|$, the set $F(J)$ is an edge dominating set of weight at most $\frac{D+1-1/c}{D}$ times the minimum.
\item If $J$ is a maximal induced matching, then $F(J)$ is an edge dominating set of weight at most $\frac{D(D+1)}{D^2+1}$ times the minimum.
\end{enumerate}
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:line} the graph $L(G)$ is $D$-regular, it has $|E|$ vertices, and $\rho(L(G))=\operatorname{mim}(G)$; the $2$-packings and the maximal $2$-packings of $L(G)$ are the induced matchings and the maximal induced matchings of $G$. Theorem~\ref{thm:regular} applied to $L(G)$ gives the three statements.
\end{proof}

\section{Guarantees, approximation and reduction}\label{sec:hyp}
Let $\mathrm{P}$, $\mathrm{RP}$ and $\mathrm{NP}$ be the classes of problems decided in polynomial time by deterministic algorithms, by randomized algorithms with one-sided error and by nondeterministic algorithms, and let $\log$ be the natural logarithm. For $d\ge2$ and a real number $r\ge1$, a \emph{polynomial-time $r$-approximation of the minimum weight for $d$} is a polynomial-time algorithm that, given a $d$-regular graph $G$ and $M\ge0$ with $w(F_0)<M$ for the triangle graph $H_M(L(G))$, returns an edge dominating set of $H_M(L(G))$ of weight at most $r$ times the minimum weight of an edge dominating set of $H_M(L(G))$. By Theorem~\ref{thm:induced}(1) this minimum weight is $(|E|-\operatorname{mim}(G))/(2d-2)$, where $E$ is the edge set of $G$.

\begin{definition}\label{def:guarantee}
Let $d\ge2$, let $D=2d-2$ and let $\rho$ be a rational number. The number $\rho$ is a \emph{guarantee for $d$} if the following hold for every $d$-regular graph $G$ with edge set $E$, every $M\ge0$ with $w(F_0)<M$ for the triangle graph $H_M(L(G))$ and every maximal induced matching $J$ of $G$.
\begin{enumerate}
\item $H_M(L(G))$ has an edge dominating set without borders of weight at most $(|E|-|J|)/D$.
\item $(|E|-|J|)/D\le\rho\,w(F')$ for every edge dominating set $F'$ of $H_M(L(G))$.
\end{enumerate}
\end{definition}

\begin{proposition}\label{prop:guarantee}
For every $d\ge2$ and $D=2d-2$, the number $\frac{D(D+1)}{D^2+1}$ is a guarantee for $d$.
\end{proposition}

\begin{proof}
Let $G$, $E$, $M$ and $J$ be as in Definition~\ref{def:guarantee} and let $n=|E|$. By Lemma~\ref{lem:line}, $L(G)$ is $D$-regular with $n$ vertices and $J$ is a maximal $2$-packing of $L(G)$. By Lemma~\ref{lem:cost-regular}, $J$ is independent and $D\operatorname{cost}(J)=n-|J|$, so $F(J)$ is an edge dominating set without borders with $w(F(J))\le\operatorname{cost}(J)=(n-|J|)/D$ by Theorem~\ref{thm:upper}. This is (1). By the proof of Theorem~\ref{thm:regular}(3), $n\le(D^2+1)|J|$, so
\[
\frac{n-|J|}D\le\frac D{D^2+1}\,n=\frac{D(D+1)}{D^2+1}\cdot\frac n{D+1},
\]
and $w(F')\ge n/(D+1)$ for every edge dominating set $F'$ of $H_M(L(G))$ by Theorem~\ref{thm:regular}(1). This is (2).
\end{proof}

\begin{theorem}\label{thm:approx}
For every $d\ge2$ and every rational number $\rho$ that is a guarantee for $d$, there is a polynomial-time $\rho$-approximation of the minimum weight for $d$.
\end{theorem}

\begin{proof}
Let $G$ be a $d$-regular graph with edge set $E$, let $D=2d-2$, let $M\ge0$ with $w(F_0)<M$ for $H=H_M(L(G))$, and put $X=L(G)$. By Lemma~\ref{lem:line}, $X$ is $D$-regular, so every edge of $F_0$ weighs $1/D$. Scan the vertices of $X$ once, starting with $J=\emptyset$, and add a vertex whenever it has distance greater than two from every vertex already chosen. Distances one and two in $X$ correspond to touching edges of $G$ and to edges of $G$ with a common touching edge, so $J$ is an induced matching of $G$; every skipped vertex stays at distance at most two from a chosen vertex, so $J$ is maximal.

Each $x\in E\setminus J$ has at most one neighbor in $J$, since two such neighbors would be at distance at most two. Let $y_x$ be that neighbor if it exists, and otherwise any neighbor of $x$, which exists since $D\ge2$. Let $e_x$ be the edge of $X$ between $x$ and $y_x$, and put into $F$ the left or right edge of $e_x$ that has the endpoint $x$.

Every vertex of $X$ outside $J$ is an endpoint of an edge of $F$. Since $J$ is independent in $X$, every border of $H$ has an endpoint outside $J$ and shares it with an edge of $F$, and so does every left or right edge with an endpoint in $E\setminus J$. The remaining edges are the left or right edges with an endpoint $j\in J$ of an edge $e$ of $X$ between $j$ and some $x$. Then $x\notin J$ and $y_x=j$, so $e_x=e$, and the edge of $F$ with the endpoint $x$ shares $w_e$ with that edge. Hence $F$ is an edge dominating set of $H$ without borders. The edges of $F$ have distinct endpoints in $E\setminus J$, so $w(F)=(|E|-|J|)/D$, and $(|E|-|J|)/D\le\rho\,w(F')$ for every edge dominating set $F'$ of $H$ since $\rho$ is a guarantee for $d$. Constructing $X$, inspecting the vertices at distance at most two and selecting the edges take polynomial time.
\end{proof} \begin{remark} Let $G$ be a $d$-regular graph with edge set $E$, let $D=2d-2$ and let $M\ge0$ with $w(F_0)<M$ for $H=H_M(L(G))$. By Lemma~\ref{lem:line}, every induced matching of $G$ is a $2$-packing of the $D$-regular graph $L(G)$, whose closed neighborhoods have $D+1$ vertices each, so $(D+1)\operatorname{mim}(G)\le|E|$ and \[\frac{|E|}{D}\le\frac{D+1}{D}\cdot\frac{|E|-\operatorname{mim}(G)}{D}.\] The set that contains, for every $x\in E$, one left or right edge with the endpoint $x$ is an edge dominating set of $H$ of weight $|E|/D$, since every edge of $H$ has an endpoint in $E$. By Theorem~\ref{thm:induced}(1), it is within the factor $(D+1)/D$ of the minimum weight, and it is built from the empty induced matching. Hence an approximation of the minimum weight within a factor close to $1$, such as the one of Theorem~\ref{thm:approx}, gives by itself no lower bound on the size of an induced matching, and Theorem~\ref{thm:approx} is consistent with part~(3) of Theorem~\ref{thm:main}. \end{remark}

\begin{definition}\label{def:mimapprox}
Let $d\ge1$ and $k\ge1$ be integers and let $r\ge1$ be a real number. A \emph{polynomial-time $r$-approximation of MIM on $d$-regular graphs} is a polynomial-time algorithm that, given a $d$-regular graph $G$, returns an induced matching of $G$ with at least $\operatorname{mim}(G)/r$ edges. For a graph $X$, let $\alpha(X)$ be the largest size of an independent set of $X$. A \emph{polynomial-time $r$-approximation of the maximum independent set problem on graphs of maximum degree at most $k$} is a polynomial-time algorithm that, given a graph $X$ of maximum degree at most $k$, returns an independent set of $X$ with at least $\alpha(X)/r$ vertices.
\end{definition}

\begin{theorem}[Reduction]\label{thm:reduction}
Let $k\ge1$ and $d\ge2k+1$ be integers and let $r\ge1$ be a real number. A polynomial-time $r$-approximation of MIM on $d$-regular graphs gives a polynomial-time $2r$-approximation of the maximum independent set problem on graphs of maximum degree at most $k$.
\end{theorem}

\begin{proof}
Let $X$ be a graph of maximum degree at most $k$. Replace every vertex $v$ of $X$ by two adjacent vertices $v_0$ and $v_1$, and for every edge $u - v$ of $X$ join both of $u_0,u_1$ to both of $v_0,v_1$. In the resulting graph $B$, the vertex $v_b$, $b\in\{0,1\}$, has degree $1+2\deg_X(v)\le2k+1\le d$. Take $d$ left copies and $d$ right copies of $B$, each numbered by the integers modulo $d$, and let $t_v=d-1-2\deg_X(v)$, so that $0\le t_v<d$. For every vertex $v_b$, every left copy $i$ and every integer $s$ with $0\le s<t_v$, join $v_b$ in the left copy $i$ to $v_b$ in the right copy $i+s$. Since $t_v<d$, these edges are distinct, and they give every copy of $v_b$, left or right, exactly $t_v$ further neighbors. The resulting graph $G$ has no loops and no parallel edges, it is $d$-regular, and it has $4d|V(X)|$ vertices.

Let $I$ be an independent set of $X$. The edges $v_0 - v_1$ for $v\in I$ in all left copies are pairwise not touching. An edge of $G$ that touches two of them joins a vertex of the pair of $u$ to a vertex of the pair of $v$ for distinct $u,v\in I$ in one left copy, since no edge joins two left copies, and such an edge exists only if $u - v$ is an edge of $X$, which it is not. These $d|I|$ edges therefore form an induced matching of $G$, and $\operatorname{mim}(G)\ge d\,\alpha(X)$.

Conversely, let $J$ be an induced matching of $G$ and choose one endpoint of every edge of $J$. The chosen vertices are distinct, and no two of them are adjacent, since an edge between them would touch two edges of $J$. One of the $2d$ copies of $B$ contains at least $|J|/(2d)$ chosen vertices. In that copy, the map $v_b\mapsto v$ is injective on the chosen vertices, because $v_0$ and $v_1$ are adjacent, and its image is independent in $X$, because the pairs of adjacent vertices of $X$ are completely joined. If $J$ is returned by the polynomial-time $r$-approximation of MIM on $d$-regular graphs, this gives an independent set of $X$ with at least
\[
\frac{|J|}{2d}\ge\frac{\operatorname{mim}(G)}{2dr}\ge\frac{\alpha(X)}{2r}
\]
vertices. For fixed $d$, constructing $G$ and extracting the independent set take polynomial time.
\end{proof}

\section{Main theorem}\label{sec:mainthm}
\begin{theorem}[Main theorem]\label{thm:main}
Let $c>0$. There is $d_0$ such that for every $d\ge\max(d_0,2)$, with $D=2d-2$, the following hold.
\begin{enumerate}
\item $\dfrac{D(D+1)}{D^2+1}\le2$ and $\dfrac{D(D+1)}{D^2+1}\le c\,\dfrac{D}{\log^2D}$.
\item Let $G$ be a $d$-regular graph with edge set $E$, and let $M\ge0$ with $w(F_0)<M$ for the triangle graph $H_M(L(G))$ of its line graph.
\begin{enumerate}
\item Every edge dominating set of $H_M(L(G))$ has weight at least $(|E|-\operatorname{mim}(G))/D$, and some edge dominating set has weight at most $(|E|-\operatorname{mim}(G))/D$; so the minimum weight is $(|E|-\operatorname{mim}(G))/D$.
\item For every maximal induced matching $J$ of $G$, the set $F(J)$ is an edge dominating set without borders, and $w(F(J))\le\frac{D(D+1)}{D^2+1}\,w(F')$ for every edge dominating set $F'$ of $H_M(L(G))$, that is, $F(J)$ weighs at most $\frac{D(D+1)}{D^2+1}$ times the minimum.
\end{enumerate}
\end{enumerate}
Moreover, the following holds.
\begin{enumerate}
\item[(3)] There are $C>0$ and $d_2$ such that for every $d\ge d_2$ and every real number $r$ with $1\le r\le d/2^{C\sqrt{\log d}}$, the existence of a polynomial-time $r$-approximation of MIM on $d$-regular graphs implies $\mathrm{P}=\mathrm{NP}$. There are $c_0>0$ and $d_3$ such that for every $d\ge d_3$ and every real number $r$ with $1\le r\le c_0\,d/\log^2d$, the existence of a polynomial-time $r$-approximation of MIM on $d$-regular graphs implies $\mathrm{RP}=\mathrm{NP}$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) The inequality $D^2+D\le2D^2+2$ is $D^2-D+2\ge0$. Since $\log^2D=o(D)$, there is $d_0\ge2$ with $\log^2D\le\frac c2D$ for all $D\ge d_0$; as $D=2d-2\ge d\ge d_0$, we get $c\,D/\log^2D\ge2\ge D(D+1)/(D^2+1)$. (2) is Theorem~\ref{thm:induced}(1) and~(3), which hold for every $d\ge2$.

(3) By the theorem of Trevisan~\cite{Trevisan2001}, there are $A>0$ and $k_0$ such that for every $k\ge k_0$ and every real number $s$ with $1\le s\le k/2^{A\sqrt{\log k}}$, a polynomial-time $s$-approximation of the maximum independent set problem on graphs of maximum degree at most $k$ implies $\mathrm{P}=\mathrm{NP}$. Let $C=A+1$ and $d_2=\max(2k_0+1,\lceil e^9\rceil)$, let $d\ge d_2$, $k=\lfloor(d-1)/2\rfloor$ and $1\le r\le d/2^{C\sqrt{\log d}}$. Then $k\ge\max(k_0,1)$, $2k+1\le d\le4k$ and $\log d\ge9$, so $2^{\sqrt{\log d}}\ge8$, and $2^{A\sqrt{\log k}}\le2^{A\sqrt{\log d}}$ since $k\le d$. Hence
\[
2r\le\frac{2d}{2^{A\sqrt{\log d}}\,2^{\sqrt{\log d}}}\le\frac{d}{4\cdot2^{A\sqrt{\log d}}}\le\frac{k}{2^{A\sqrt{\log k}}}.
\]
By Theorem~\ref{thm:reduction}, a polynomial-time $r$-approximation of MIM on $d$-regular graphs gives a polynomial-time $2r$-approximation of the maximum independent set problem on graphs of maximum degree at most $k$, so $\mathrm{P}=\mathrm{NP}$. The factor $2$ lost by Theorem~\ref{thm:reduction} and the factor $d/k\le4$ are absorbed into $C=A+1$, since the additional factor $2^{\sqrt{\log d}}\ge8$ of $2^{C\sqrt{\log d}}$ covers both.

By the theorem of Bhangale and Khot~\cite[Theorem~1.3]{BhangaleKhot2022}, which uses the randomized sparsification of Austrin, Khot and Safra~\cite{AustrinKhotSafra2011}, there are $a>0$ and $k_0$ such that for every $k\ge k_0$, approximating the maximum independent set problem on graphs of maximum degree at most $k$ within a factor $a\,k/\log^2k$ is NP-hard under randomized reductions. Let $c_0=a/6$ and $d_3=\max(2k_0+1,6)$, let $d\ge d_3$, $k=\lfloor(d-1)/2\rfloor$ and $1\le r\le c_0\,d/\log^2d$. Then $k\ge\max(k_0,2)$, $2k+1\le d\le3k$ and $0<\log k\le\log d$, so
\[
2r\le\frac{a\,d}{3\log^2d}\le\frac{a\,k}{\log^2d}\le\frac{a\,k}{\log^2k}.
\]
By Theorem~\ref{thm:reduction}, a polynomial-time $r$-approximation of MIM on $d$-regular graphs gives a polynomial-time $2r$-approximation of the maximum independent set problem on graphs of maximum degree at most $k$. Composed with the randomized reduction from an NP-complete problem, it gives $\mathrm{NP}\subseteq\mathrm{BPP}$, and therefore $\mathrm{NP}=\mathrm{RP}$ by the theorem of Ko~\cite{Ko1982}. The factor $2$ lost by Theorem~\ref{thm:reduction} and the factor $d/k\le3$ are absorbed into $c_0=a/6$. Theorem~\ref{thm:reduction} is deterministic; the range $c_0\,d/\log^2d$, which is larger than $d/2^{C\sqrt{\log d}}$ for all sufficiently large $d$, and the conclusion $\mathrm{RP}=\mathrm{NP}$ both come from the randomized reduction of Bhangale and Khot.
\end{proof}

\begin{corollary}\label{cor:decision}
Let $G$ be a $d$-regular graph with $d\ge2$ and edge set $E$, let $D=2d-2$, let $M\ge0$ with $w(F_0)<M$, and let $k$ be a rational number. Then $\operatorname{mim}(G)\ge k$ if and only if $H_M(L(G))$ has an edge dominating set of weight at most $(|E|-k)/D$.
\end{corollary}

\begin{proof}
If $\operatorname{mim}(G)\ge k$, Theorem~\ref{thm:main}(2)(a) gives an edge dominating set of weight at most $(|E|-\operatorname{mim}(G))/D\le(|E|-k)/D$. Conversely, an edge dominating set of weight at most $(|E|-k)/D$ has weight at least $(|E|-\operatorname{mim}(G))/D$ by Theorem~\ref{thm:main}(2)(a), so $\operatorname{mim}(G)\ge k$.
\end{proof}

\begin{proposition}\label{prop:ugc}
Assume the Unique Games Conjecture~\cite{Khot2002}, which was proved by OpenAI~\cite{OpenAI2026UGC,Moshkovitz2026}. Then there are $c_1>0$ and $d_4$ such that for every $d\ge d_4$ and every real number $r$ with $1\le r\le c_1\,d/\log^2d$, the existence of a randomized polynomial-time algorithm that, for every $d$-regular graph $G$, returns with probability at least $2/3$ an induced matching with at least $\operatorname{mim}(G)/r$ edges implies $\mathrm{RP}=\mathrm{NP}$, and hence $\mathrm{NP}\subseteq\mathrm{BQP}$.
\end{proposition}

\begin{proof}
By the theorem of Austrin, Khot and Safra~\cite{AustrinKhotSafra2011}, there are $a'>0$ and $k_0$ such that for every $k\ge k_0$, approximating the maximum independent set problem on graphs of maximum degree at most $k$ within a factor $a'\,k/\log^2k$ is UG-hard under randomized reductions. Under the Unique Games Conjecture, this problem is therefore NP-hard under randomized reductions. Let $c_1=a'/6$ and $d_4=\max(2k_0+1,6)$, let $d\ge d_4$, $k=\lfloor(d-1)/2\rfloor$ and $1\le r\le c_1\,d/\log^2d$. Then $k\ge\max(k_0,2)$, $2k+1\le d\le3k$ and $0<\log k\le\log d$, so
\[
2r\le\frac{a'\,d}{3\log^2d}\le\frac{a'\,k}{\log^2d}\le\frac{a'\,k}{\log^2k}.
\]
The construction in the proof of Theorem~\ref{thm:reduction} is deterministic and calls the algorithm for MIM once, so such an algorithm gives a randomized polynomial-time algorithm that, for every graph of maximum degree at most $k$, returns with probability at least $2/3$ an independent set within the factor $2r$ of the maximum; repeating it and keeping the largest independent set makes the probability of failure as small as needed. Composed with the randomized reduction from an NP-complete problem, it gives $\mathrm{NP}\subseteq\mathrm{BPP}$, and therefore $\mathrm{NP}=\mathrm{RP}$ by the theorem of Ko~\cite{Ko1982}. This is the conclusion of the second range of Theorem~\ref{thm:main}(3), with $a'$ in place of $a$, for randomized algorithms and without the theorem of Bhangale and Khot. Since $\mathrm{RP}\subseteq\mathrm{BPP}$~\cite{Gill1977} and $\mathrm{BPP}\subseteq\mathrm{BQP}$~\cite{BernsteinVazirani1997}, $\mathrm{NP}=\mathrm{RP}$ gives $\mathrm{NP}\subseteq\mathrm{BQP}$.
\end{proof}

\section{From edge domination to induced matchings}\label{sec:edstomim}
Let $d\ge2$, let $G$ be a $d$-regular graph with $n$ vertices and $m\ge1$ edges, let $D=2d-2$ and
\[
\Psi(D)=\frac{D^2+1}{(D+1)\log^2D}.
\]
By Lemma~\ref{lem:line}, the line graph $L(G)$ is $D$-regular. In the \emph{conflict graph} $Q=L(G)^2$ the vertices are the edges of $G$, and two edges are adjacent if they touch or an edge touches both; the maximum degree of $Q$ is at most $2d(d-1)$, and the induced matchings of $G$ are the independent sets of $Q$. A set of edges of a graph is an edge dominating set if every edge of the graph shares an endpoint with an edge of the set; in the minimum weighted edge dominating set problem, the edges have non-negative integer costs and an edge dominating set of minimum total cost is sought. We use a polynomial-time algorithm for this problem on arbitrary graphs that returns an edge dominating set of expected cost at most $\rho$ times the minimum, where $\rho\ge1$ is a known fixed rational number; a guarantee for every call also suffices. Fujito and Nagamochi~\cite{FujitoNagamochi2002} give such an algorithm with $\rho=2$. We consider the following uniform statement: there are an absolute constant $\kappa$ and a degree $d_\kappa$ such that for every $d\ge d_\kappa$ an algorithm whose running time is polynomial for every input and every choice of random bits returns, for every $d$-regular graph $G$, an induced matching $J$ with $|J|\ge\operatorname{mim}(G)/(\kappa\rho\,\Psi(D))$ with probability at least $2/3$.

Throughout the rest of this section let $d\ge4096$ and
\[
\ell=\lceil\log_2D\rceil,\qquad b=d/\ell^2.
\]
Then $\ell\le\log_2d+2$, $b>8$ and $20\ell\le d$, by comparison at $d=4096$ and monotonicity, and since $\ell\ge\log D/\log2$ and $(D^2+1)/(D+1)\ge2d-3$,
\[
\frac{16b}{\Psi(D)}\le\frac{16d\log^22}{2d-3}<4.
\]

\subsection{A randomized polynomial-time algorithm}\label{sec:polyalg}
The algorithm works on a list of vertex sets, called regions. For a region $V'$ let $H=G[V']$; the procedure of Section~\ref{sec:local} computes an orthonormal rational basis in which the off-diagonal part of the adjacency matrix $A_H$ has operator norm at most $b/4$. Let $s_H$ be the number of diagonal entries below $-b/2$ in this basis. The region is \emph{eligible} if
\begin{equation}\label{eq:cap}
(20\ell)^{s_H}\le n^5.
\end{equation}
In a region that is not eligible no enumeration is done. A region is eligible if $A_H$ has at most five eigenvalues below $-b/4$, since then $s_H\le5$ by the min--max principle (see the proof of Lemma~\ref{lem:local}) and $(20\ell)^5\le d^5\le n^5$. All thresholds use the degree $d$ of $G$.

\paragraph{Regions and coverage.} If $V(G)$ is eligible, it is the only region. Otherwise, for every vertex $v$ test the set $N_2[v]$ of the vertices at distance at most $2$ from $v$, and keep the eligible ones, with distinct centers giving distinct entries of the list. Write the list as $(V_i)_{i\in I}$. Two indices are \emph{incompatible} if their regions intersect or an edge of $G$ joins them. Let $\Gamma_i$ consist of $i$ and all indices incompatible with $i$. For an edge $u-v$ let $\operatorname{cov}(u-v)=\sum_{i:\,u,v\in V_i}1/|\Gamma_i|$, and let
\begin{equation}\label{eq:mu}
\mu=\min_{u-v\in E(G)}\operatorname{cov}(u-v).
\end{equation}
An edge in no region has coverage $0$. The regions that contain a given edge are pairwise incompatible, so $0\le\mu\le1$; for the single region $V(G)$, $\mu=1$.

\paragraph{Local sets.} For a set $S$ of edges let $\Phi(S)=|S|-\rho\,|E(Q[S])|$. For every region $V_i$ in the list, Lemma~\ref{lem:local} computes in polynomial time a set $S_i$ of edges of $G[V_i]$ with
\[
\Phi(S_i)\ge\frac{\operatorname{mim}(G[V_i])}{16\rho b}.
\]
These sets are computed once and need not be induced matchings.

\paragraph{One call.} For a set $S$ of edges, give every edge of $Q[S]$ the cost $\lfloor\rho|S|\rfloor+1$ and attach to every $z\in S$ a new path $z-z'-z''$ whose edges $z-z'$ and $z'-z''$ have the costs $1$ and $0$. A vertex cover of $Q[S]$ gives an edge dominating set of the same cost, formed by the edges $z-z'$ for the vertices $z$ of the cover and all edges $z'-z''$. If an answer of the approximation contains an edge of $Q[S]$, it is replaced by all edges $z-z'$ and $z'-z''$, which costs less. The vertices $z$ whose edges $z-z'$ are selected form a vertex cover $T$ of $Q[S]$, since every edge of $Q[S]$ is dominated, and the minimum cost of an edge dominating set equals the minimum size of a vertex cover of $Q[S]$. Hence $\mathbb E[|T|\mid S]\le\rho\,|E(Q[S])|$, and $S\setminus T$ is an induced matching of conditional expected size at least $\Phi(S)$.

\paragraph{A trial.} Give every index an independent uniform integer priority made of $\lceil\log_2(2n^2)\rceil$ fair bits, and keep $i$ only if its priority is larger than the priorities of all other indices in $\Gamma_i$. Let $S$ be the union of the sets $S_i$ of the kept indices, make one call of the approximation on the instance above for $S$, and decode the induced matching $S\setminus T$; if $S$ is empty, take the empty matching. Extend the result greedily to a maximal induced matching of $G$. The algorithm runs $2n$ independent trials, with fresh randomness for the approximation, and returns the largest induced matching found, compared also with the candidate of the degree classes in Section~\ref{sec:trap}.

\begin{theorem}\label{thm:polymim}
For every $d$-regular graph $G$ with $d\ge4096$, the algorithm runs in polynomial time for every choice of random bits, calls the approximation at most $2n$ times and returns an induced matching $J$ with
\[
|J|\ge\frac{\operatorname{mim}(G)}{R_d},\quad R_d=\frac{1+2d(d-1)}{2d-1},\qquad\text{and}\qquad\Pr\Bigl[|J|\ge\frac{\mu\operatorname{mim}(G)}{16\rho\,\Psi(D)}\Bigr]\ge\frac23.
\]
\end{theorem}

\begin{proof}
Every trial returns a maximal induced matching, whose closed neighborhoods in $Q$ cover all edges, and $J$ is at least as large; the closed neighborhoods in $L(G)$ of the edges of a maximum induced matching are disjoint. So $(2d-1)\operatorname{mim}(G)\le m\le(1+2d(d-1))|J|$.

All priorities are different with probability at least $1-\binom n2/(2n^2)\ge1/2$, and given that they are different their order is uniform, so every index $i$ is kept with probability at least $1/(2|\Gamma_i|)$. Kept indices are compatible, so the edges of their sets do not conflict and the potentials add. Let $Z$ be the size of the induced matching of a trial and fix a maximum induced matching $O$. Since $O\cap E(G[V_i])$ is an induced matching of $G[V_i]$, linearity of expectation gives
\[
\mathbb EZ\ge\sum_{i\in I}\frac{\Phi(S_i)}{2|\Gamma_i|}\ge\frac1{32\rho b}\sum_{i\in I}\frac{|O\cap E(G[V_i])|}{|\Gamma_i|}=\frac1{32\rho b}\sum_{e\in O}\operatorname{cov}(e)\ge\frac{\mu\operatorname{mim}(G)}{32\rho b}.
\]
Let $\theta=\mu\operatorname{mim}(G)/(64\rho b)$. Since $16b\le4\Psi(D)$, $\theta\ge\mu\operatorname{mim}(G)/(16\rho\,\Psi(D))$. If $\theta\le1$, the bound holds because $J$ is not empty. Otherwise $Z\le\operatorname{mim}(G)$ gives $2\theta\le\mathbb EZ\le\theta+\operatorname{mim}(G)\Pr[Z\ge\theta]$, so a trial reaches $\theta$ with probability at least $\theta/\operatorname{mim}(G)>1/n$, and all $2n$ trials fail with probability at most $(1-1/n)^{2n}\le e^{-2}<1/3$. Neither $\operatorname{mim}(G)$ nor $\theta$ is needed to run the algorithm.

There are at most $n+1$ eligibility tests and at most $n$ regions; in each region at most $n$ values of $k$ and at most $n^5$ guesses for each value are examined, and every computation has polynomial bit length, by Section~\ref{sec:local}. A trial uses a fixed polynomial number of random bits, the approximation runs in polynomial time, and no step waits for a successful sample.
\end{proof}

\paragraph{The exception condition.} The graph $G$ satisfies the \emph{exception condition} if the edges $e$ with $\operatorname{cov}(e)<1/11$ form a graph whose maximum matchings have at most $n/(2\ell^2)$ edges. This condition allows $\mu=0$ and is tested in polynomial time by computing a maximum matching. Under it, and also when $\mu\ge1/22$, Theorem~\ref{thm:threshold} gives the factor $9\Psi(D)$ for every choice of random bits.

\subsection{An unconditional bound outside the coverage test}\label{sec:outside}
A second induced matching is computed independently of the regions, with the greedy preprocessing and local exchanges of Gotthilf and Lewenstein~\cite{GotthilfLewenstein2006} and of F\"urst, Leichter and Rautenbach~\cite{FurstLeichterRautenbach2018}. The counting argument below bounds the edges leaving the vertices with exactly one matched neighbor, also when the remaining graph is not regular.

\begin{theorem}\label{thm:outside}
Let $d\ge4096$ and let $G$ be a $d$-regular graph with $n$ vertices and $m$ edges. Add to the algorithm of Section~\ref{sec:polyalg} the deterministic computation below, and let $J$ be the larger of the two induced matchings. For every choice of random bits,
\[
|J|\ge\frac{144m}{193d^2}\ge\frac{\operatorname{mim}(G)}{A_d},\qquad A_d=\frac{193d^2}{144(2d-1)}=\frac{193(D+2)^2}{576(D+1)}<R_d.
\]
The additional computation takes time $O(n^2+nm^2)$ and makes no call of the approximation; the combined algorithm makes at most $2n$ calls and keeps the guarantee of Theorem~\ref{thm:polymim}.
\end{theorem}

\paragraph{The deterministic computation.} For an induced subgraph $H$ of $G$ and an edge $g=u-v$ of $H$, let $U_g=N_H[u]\cup N_H[v]$ and let $c_H(g)$ be the number of edges of $H$ with an endpoint in $U_g$, that is, $g$ and the edges of $H$ that conflict with it. The degree bound $d$ of $G$ is kept throughout. Let
\[
f=\tfrac{193}{144}d^2,\qquad T=2d^2-f=\tfrac{95}{144}d^2.
\]
\begin{enumerate}
\item Start with $H=G$ and $J_1=\varnothing$. While some edge $g$ of $H$ has $c_H(g)\le f$, add $g$ to $J_1$ and delete $U_g$ from $H$.
\item In the remaining graph $H$, start with $J_2=\varnothing$. Add an edge whenever possible; if no addition is possible, try to replace one edge of $J_2$ by two edges outside $J_2$. Each move must keep $J_2$ an induced matching, and after a replacement additions are tested again. Stop when neither move is possible.
\item The second candidate is $J_1\cup J_2$.
\end{enumerate}

All edges kept in the later steps are compatible with $J_1$, so $J_1\cup J_2$ is an induced matching. In the rest of this subsection, $H$ denotes the graph at the end of step~1. Write $e_H(S)$ for the number of edges of $H$ with both endpoints in a vertex set $S$, and $e_H(S,S')$ for the number of edges between disjoint sets $S$ and $S'$. For an edge $g=u-v$ of $H$ let $t_g=|N_H(u)\cap N_H(v)|$; then $|U_g|\le2d-t_g$. Every edge $g$ of $H$ has $c_H(g)>f$, so
\begin{equation}\label{eq:residual}
e_H(U_g)+d\,t_g=\sum_{w\in U_g}\deg_H(w)-c_H(g)+d\,t_g<T,
\end{equation}
since the sum of the degrees counts every edge inside $U_g$ twice and every edge leaving $U_g$ once, and it is at most $d|U_g|\le d(2d-t_g)$.

Let $A$ be the set of endpoints of $J_2$, let $B$ be the set of vertices outside $A$ with a neighbor in $A$, and let $Z=V(H)\setminus(A\cup B)$. No edge joins $A$ and $Z$, and $Z$ is independent, by the maximality of $J_2$. Let $P$ be the set of vertices of $B$ with exactly one neighbor in $A$, and partition $P$ into the sets $P_e$ according to the edge $e\in J_2$ that contains this neighbor.

\begin{lemma}\label{lem:private}
For every edge $e\in J_2$, $e_H(P_e,Z)\le49d^2/72$.
\end{lemma}

\begin{proof}
Let $e=x-y$, and split $P_e$ into the set $X$ of the vertices whose neighbor in $A$ is $x$ and the set $Y$ of the vertices whose neighbor in $A$ is $y$. For $w\in P_e$ let $S_w=N_H(w)\cap Z$, and let $W=\sum_{w\in P_e}|S_w|=e_H(P_e,Z)$. Every edge from a vertex $w\in P_e$ to $S_w$, and the edge from $w$ to its neighbor in $A$, conflict with $e$ and with no other edge of $J_2$, so no two different edges of this kind are compatible, since otherwise replacing $e$ by them would be a possible move.

Consequently, if $w,w'\in P_e$ are not adjacent, then $S_w$ and $S_{w'}$ are nested: otherwise a vertex of $S_w\setminus S_{w'}$ and a vertex of $S_{w'}\setminus S_w$ give two compatible edges, since $Z$ is independent. If moreover $w\in X$ and $w'\in Y$, then $S_w=S_{w'}$; for instance, for $c\in S_w\setminus S_{w'}$ the edges $w-c$ and $w'-y$ would be compatible.

Suppose that $W>49d^2/72$. Choose $u\in P_e$ with $h=|S_u|$ largest, exchanging $x$ and $y$ if necessary so that $u\in X$, and let $S=S_u$; then $0<h\le d$. Partition $X$ and $Y$ as follows:
\[
\begin{array}{c|ccc}
&S_w=S&S_w\subsetneq S&S_w\not\subseteq S\\\hline
w\in X&i&p&z_X\\
w\in Y&j&q&z_Y
\end{array}
\qquad r=i+j,\quad z=z_X+z_Y,
\]
and call the three columns full, partial and outside. Every outside vertex is adjacent to every full vertex, since a set with at most $h$ elements that is not contained in $S$ is not comparable with $S$; every outside vertex is also adjacent to every partial vertex on the other side, and every partial vertex is adjacent to every full vertex on the other side.

\emph{Case 1: $j=0$.} The vertex $u$ is adjacent to all of $Y$ and to all outside vertices of $X$, so $|Y|+z_X\le d-h$. Let $s=i+p$. If $s\le d/2$, then $W\le h(s+d-h)\le h(3d/2-h)\le9d^2/16$, a contradiction. Hence $s>d/2$. For the edge $g=x-u$, the set $U_g$ contains $X\cup Y\cup S$, so it contains both endpoints of all edges from full and partial vertices to $Z$. Every outside vertex of $Y$ has $s$ edges to the full and partial vertices of $X$, inside $U_g$ and different from the edges counted before, and at most $d-s<s$ edges to $Z$. Finally, every outside vertex of $X$ is a common neighbor of $x$ and $u$, so $z_X\le t_g$, and these vertices have at most $dz_X\le d\,t_g$ edges to $Z$. By~\eqref{eq:residual}, $W\le e_H(U_g)+d\,t_g<T<49d^2/72$, a contradiction.

\emph{Case 2: $j>0$.} Choose a full vertex $v\in Y$. The degrees of $v$ and $u$ give $p+z\le d-h$ and $q+z\le d-h$. Since $W\le h(r+p+q+z)$,
\[
r\ge W/h-2(d-h),\qquad r+\min(p,q)\ge W/h-(d-h).
\]
In particular $r>h/2$ and $2r+\min(p,q)>d$, as one sees by substituting $W>2d^2/3$ in the first bound and in the sum of the two bounds and using
\[
\frac{2d^2}{3h}-2(d-h)-\frac h2=\frac{(3h-2d)^2}{6h},\qquad\frac{4d^2}{3h}-3(d-h)-d=\frac{(3h-2d)^2}{3h}.
\]
Every outside vertex has at least $r+\min(p,q)$ neighbors in $P_e$, and therefore at most $d-r-\min(p,q)\le r$ neighbors in $Z$.

For $c\in S$ and the edge $g=u-c$, the set $U_g$ contains $S$, all full vertices, all outside vertices and all partial vertices of $Y$: the full vertices are neighbors of $c$, and the outside vertices and the partial vertices of $Y$ are neighbors of $u$. The following sets of edges inside $U_g$ are pairwise disjoint.
\begin{itemize}
\item The edges into $Z$ from the full vertices and from the partial vertices of $Y$.
\item The $rz$ edges from the outside vertices to the full vertices, which are at least as many as the edges from the outside vertices to $Z$.
\item The $iq$ edges from the full vertices of $X$ to the partial vertices of $Y$.
\item The edges into $Z$ from every partial vertex $w$ of $X$ with $c\in S_w$.
\end{itemize}
Averaged over the $h$ choices of $c$, the number of edges into $Z$ from a partial vertex $w$ of $X$ that are not counted is at most $|S_w|(1-|S_w|/h)\le h/4$. So~\eqref{eq:residual}, and the same count for the edges $v-c$, give
\[
W\le T+ph/4-iq,\qquad W\le T+qh/4-jp.
\]
Let $z_0=W-T$, $l=\min(p,q)$ and $l'=\max(p,q)$. The two bounds give $z_0\le lh/4$ and, since $iq+jp\ge(i+j)l$ and $i+j>h/2$,
\[
2z_0\le\frac{(l+l')h}4-(i+j)l\le\frac{l'h}4-\frac{lh}4\le\frac{l'h}4-z_0.
\]
Hence $z_0\le l'h/12\le(d-h)h/12\le d^2/48$, since $l'\le d-h$, and $W\le T+d^2/48=49d^2/72$. This contradiction proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:outside}]
Let $s=|J_2|$, $a=e_H(A,B)$ and $l=|B\setminus P|$. Counting the edges at $A$, and the neighbors in $A$ of the vertices of $B$, gives $|B|+l\le a\le2(d-1)s$. By Lemma~\ref{lem:private} and the degrees in $B$,
\[
e_H(B,Z)\le\frac{49d^2}{72}s+dl,\qquad2e_H(B)+e_H(B,Z)\le d|B|-a.
\]
The only edges inside $A$ are the $s$ edges of $J_2$, so
\begin{align*}
2|E(H)|&=2s+2a+2e_H(B)+2e_H(B,Z)\le2s+a+d|B|+e_H(B,Z)\\
&\le2s+(d+1)a+\frac{49d^2}{72}s\le\frac{193d^2}{72}s=2fs.
\end{align*}
Step~1 deletes at most $f$ edges for every edge of $J_1$, so $m\le f(|J_1|+|J_2|)$. In $G$, the $2d-1$ edges that touch or equal an edge of a maximum induced matching are different for different edges of it, so $(2d-1)\operatorname{mim}(G)\le m$, which proves the bound. The comparison with $R_d$ follows from $1+2d(d-1)-f=95d^2/144-2d+1>0$.

For the running time, the adjacency matrices of $G$ and of $Q$ are built in time $O(n^2+m^2)$; as $H$ is an induced subgraph, the conflicts of the remaining edges do not change. Every greedy step computes all values $c_H(g)$ by scanning the remaining pairs, and every local step computes, for every edge outside $J_2$, the list of its conflicts in $J_2$: an empty list allows an addition, and a replacement exists exactly when two compatible edges have the same list with one element. Every test takes time $O(m^2)$ per step, every successful step increases $|J_1|+|J_2|$ by one, and this sum is at most $n/2$, which gives the time bound in the adjacency-matrix model and the space bound $O(n^2+m^2)$. The threshold is tested with integers by comparing $144c_H(g)$ with $193d^2$. The larger of the two candidates satisfies every lower bound of either, with no further random bits or calls.
\end{proof}

\subsection{Computing the local sets}\label{sec:local}
Fix a region $V'$ in the list and let $H=G[V']$, which need not be regular. Let $A=A_H$, whose operator norm is at most $d$, and let $B$ be the unsigned vertex-edge incidence matrix of $H$. Since $H$ is an induced subgraph of $G$, two edges of $H$ conflict in $G$ exactly when they conflict in $H$. For an integer $k\ge1$ let
\[
\mathcal P_k=\{y\in\mathbb R^{E(H)}:y\ge0,\ \mathbf1^{\mathsf T}y=k,\ By\le\mathbf1\},
\]
and write $x=By$, so that $\|x\|_2^2\le\sum_vx_v=2k$. For the indicator vector of an induced matching of $H$ with $k$ edges, the vector $x^*$ of its endpoints satisfies $(x^*)^{\mathsf T}Ax^*=2k$.

\begin{lemma}\label{lem:local}
For every region in the list, a set $S'$ of edges of $H$ with $\Phi(S')\ge\operatorname{mim}(H)/(16\rho b)$ can be computed in polynomial time.
\end{lemma}

\begin{proof}
For $k=1,\dots,\lfloor|V'|/2\rfloor$, skip the values with empty $\mathcal P_k$, found by linear programming. For every other $k$, the search below gives candidate points, and those with
\begin{equation}\label{eq:energy}
x^{\mathsf T}Ax\le8bk
\end{equation}
are kept; the search finds one whenever $k\le\operatorname{mim}(H)$.

\emph{Rounding.} For different conflicting edges $e$ and $f$ of $H$, the entry $(B^{\mathsf T}AB)_{ef}$ is at least $1$, also when $e$ and $f$ touch, and all entries are non-negative. Hence
\[
\sum_{\{e,f\}\in E(Q[E(H)])}y_ey_f\le\tfrac12x^{\mathsf T}Ax\le4bk.
\]
Choose every edge $e$ of $H$ independently with probability $y_e/q$, where $q=8\rho b$; then the expected potential is at least $k/q-4\rho bk/q^2=k/(16\rho b)$. Fix the membership of the edges one at a time to the value with the larger conditional expectation, which is computed exactly from the linear and pair terms. Return a set of largest potential among the sets obtained in this way and the empty set; the value $k=\operatorname{mim}(H)$ gives the bound if $\operatorname{mim}(H)>0$.

\emph{Search.} Compute an orthonormal rational basis $(u_j)$ with diagonal entries $a_j=u_j^{\mathsf T}Au_j$ and off-diagonal part of operator norm at most $b/4$, as described below, and let $s=s_H$ be the number of entries with $a_j<-b/2$, numbered first. Let $h_j=-a_j$ for $j\le s$ and let $P$ collect the terms with $a_j>0$. Then
\[
A=P-\sum_{j=1}^sh_ju_ju_j^{\mathsf T}+\widetilde R,\qquad0\preceq P\preceq dI,\qquad0<h_j\le d,\qquad\|\widetilde R\|_2\le3b/4,
\]
where $\widetilde R$ also contains the discarded small negative terms. On the span of $u_1,\dots,u_s$ every unit vector has Rayleigh quotient below $-b/4$, so $s$ is at most the number of eigenvalues of $A$ below $-b/4$, by the min--max principle. Let $U=(u_1,\dots,u_s)$. Cover the ball of radius $\sqrt{2k}$ in $\mathbb R^s$ by guesses of accuracy $\sqrt{2k}/\ell$, and for every guess $z$ minimize the convex quadratic function
\[
f_z(x)=x^{\mathsf T}Px-2\sum_jh_jz_ju_j^{\mathsf T}x+\sum_jh_jz_j^2+\tfrac32bk,\qquad x=By,\quad y\in\mathcal P_k.
\]
Completing squares gives
\[
0\le f_z(x)-x^{\mathsf T}Ax=\sum_jh_j(u_j^{\mathsf T}x-z_j)^2+\tfrac32bk-x^{\mathsf T}\widetilde Rx\le d\|U^{\mathsf T}x-z\|_2^2+3bk.
\]
For the guess near $U^{\mathsf T}x^*$, the value at $x^*$ is at most $2k+2dk/\ell^2+3bk\le7bk$, so a minimization with additive error $bk$ gives~\eqref{eq:energy}.
\end{proof}

\paragraph{Rational list of guesses.} If $s=0$, use only the empty vector. Otherwise let $a=\lceil\sqrt{2k}\rceil$, $j=\lceil\sqrt s\rceil$ and $\delta=a/(\ell j)$, and enumerate $z=\delta w$ for $w\in\mathbb Z^s$ with $\|w\|_2\le3\ell\sqrt s$. Rounding the wanted projection coordinatewise has error at most $\delta\sqrt s/2\le\sqrt{2k}/\ell$, and its integer vector has norm at most $\ell j+\sqrt s/2\le3\ell\sqrt s$. The unit cubes centered at these integer vectors have disjoint interiors and lie in the ball of radius $(3\ell+1/2)\sqrt s$, whose volume is at most $((3\ell+1/2)\sqrt{2\pi e})^s\le(20\ell)^s$, by integrating $\exp(-\|x\|_2^2/(2(3\ell+1/2)^2))$ over the ball and over the whole space; for an eligible region this is at most $n^5$. Enumerating prefixes that satisfy the bound on the squared norm costs a polynomial overhead per vector, since every such prefix extends by zeros.

\paragraph{Convex minimization.} Start at an extreme point of $\mathcal P_k$ found by linear programming. In iteration $t\ge0$, minimize the linear form given by the gradient over $\mathcal P_k$ by rational linear programming, obtaining $v$, and move from $y$ toward $v$ by $\gamma_t=2/(t+2)$. Since $\|Bv-By\|_2^2\le8k$, convexity and the exact quadratic expansion give $g_{t+1}\le(1-\gamma_t)g_t+8dk\gamma_t^2$ for the gap $g_t$ in the objective; the first step gives $g_1\le8dk$, and induction gives $g_t\le32dk/(t+2)$ for $t\ge1$, so $32\ell^2$ iterations suffice. Rational linear programs with these feasible constraints have optimal extreme points of polynomial bit length, and the polynomially many rational updates keep the bit length polynomial.

\paragraph{Rational diagonal approximation.} Start with $A$ and apply orthogonal plane rotations by similarity. While the off-diagonal Frobenius norm exceeds $b/4$, take an off-diagonal entry $p$ of largest absolute value; then $|p|>b/(4n)$. A real rotation by an angle of absolute value at most $\pi/4$ makes it zero. Use the rational parametrization $((1-t^2)/(1+t^2),2t/(1+t^2))$ of cosine and sine and test $t$ on a mesh of step $1/(100nd)$ in $[-1,1]$; this leaves an entry of absolute value at most $|p|/2$, because the angle is $2\arctan t$ and the rotated entry has derivative in $t$ bounded by $4d$, as $\|A\|_2\le d$. The squared off-diagonal norm decreases by at least $3p^2/2$, since the other affected off-diagonal pairs keep their sums of squares; its initial value is at most $nd$, so polynomially many rotations suffice. The product basis is rational with polynomial bit length, with the product of the denominators of the rotations as a common denominator, and the remaining off-diagonal matrix has operator norm at most $b/4$.

\subsection{Regular graphs with no eligible regions}\label{sec:empty}
For an integer $a\ge32$ put $t=2^a$, $r=a^2$, $s=r+1$ and $p=t^3$. For $\delta\in\{0,1\}$ let $G_\delta$ be the disjoint union of $p$ identical components. A component has blocks $L_1,\dots,L_s,R_1,\dots,R_s$, each with $t$ vertices. Join $L_i$ completely to $R_j$ whenever $i\ne j$. For $\delta=1$ also put a perfect matching inside each block. These graphs have $d=rt+\delta$ and $n=2st^4$.

\begin{proposition}\label{prop:noregions}
Both graphs have $\mu=0$ and fail the exception condition.
\end{proposition}

\begin{proof}
For a vertex $v$ of $L_i$, the set $N_2[v]$ contains all left blocks of its component and all right blocks except $R_i$; the other case is symmetric. On this set, give the value $\lambda_j$ to every vertex of the blocks of index $j$, with $\lambda_i=0$ and $\sum_j\lambda_j=0$. The adjacency matrix multiplies this vector by $\delta-t$. This gives an eigenspace of dimension at least $s-2=r-1$, also present on the whole graph, with the value $0$ on the omitted block and on the other components.

Since $\ell>a$ and $d=a^2t+\delta$, we have $b<t$ and $\delta-t<-3b/4$. By the min--max principle, the diagonal approximation with error at most $b/4$ has at least $r-1$ diagonal entries below $-b/2$. As $\log_2n\le5a$ and $r-1>25a$, we have $(20\ell)^{r-1}>n^5$, so all regions fail~\eqref{eq:cap}, and every edge has coverage $0$. Pairing each $L_i$ with $R_{i+1}$ cyclically gives a perfect matching, so the edges with coverage below $1/11$ have a matching with $n/2$ edges.
\end{proof}

\begin{proposition}\label{prop:randomorder}
Fix $\rho$ and $C>0$. On $G_1$ there are greedy orders for which the algorithm of Theorem~\ref{thm:polymim}, without the additional candidates, has ratio at least $d/4$. Even with a new uniformly random order of the edges in each of the $2n$ greedy extensions, the probability of the factor $C\rho\,\Psi(D)$ tends to $0$.
\end{proposition}

\begin{proof}
Write $K=st/2$. In each component, the edges inside the left blocks form an induced matching with $K$ edges. An induced matching using only edges inside blocks uses at most $s$ blocks, since the graph on the blocks has a perfect matching. If an edge between $L_i$ and $R_j$ is selected, the only available blocks are $L_j$ and $R_i$. They are completely joined, so at most $\max\{1,t/2\}=t/2$ more edges can be selected. This proves $\operatorname{mim}(G_1)=pK$. The same count shows that choosing first, in every component, an edge between $L_1$ and $R_2$ and an edge between $L_2$ and $R_1$ gives a maximal induced matching with $2p$ edges and ratio $st/4\ge d/4$.

No region contributes edges. All edges inside blocks lie in one orbit of the automorphism group, and all edges between blocks in another one, by permuting the block indices, swapping the two sides and permuting the matched pairs inside the blocks. Every degree class of $Q$ is a union of orbits, and neither orbit is independent in $Q$, so the degree classes contribute nothing.

Under a uniform order, the first edge of a component lies inside a block with probability $1/d$. After a first edge between blocks, there are $t^2$ available edges between blocks and $t$ available edges inside blocks, so the next available edge lies inside a block with probability $1/(t+1)$. For the number $X$ of edges selected in one component this gives
\[
0\le X\le K,\qquad\mathbb EX\le2+\frac Kd+\frac t{2(t+1)}<4.
\]
The orders restricted to distinct components are independent, as one sees by ordering independent continuous priorities. For $0\le x\le1$, convexity gives $e^x\le1+2x$. Hence $\mathbb E\,e^{X/K}\le e^{8/K}$, and Markov's inequality applied to the product over the components gives
\[
\Pr\Bigl[\sum_{\alpha=1}^pX_\alpha\ge10p\Bigr]\le e^{-2p/K}.
\]
Since $p/K=2t^2/s$, this probability is $o(1)$ even after a union bound over the $2n$ trials. Outside this event the ratio is at least $st/20\ge d/20$, whereas $C\rho\,\Psi(D)=o(d)$. The uniform order only compares greedy rules; the algorithm samples no random permutations.
\end{proof}

\paragraph{An exact extra candidate on $G_1$.} For every input, let $T_0$ be the set of the edges $u-v$ with $N_G[u]=N_G[v]$. If $Q[T_0]$ is bipartite, take the larger color class in each connected component and unite these choices. This is an independent set of $Q$, that is, an induced matching, and costs $O(nm+m^2)$ additional time with the adjacency matrices already available. On $G_1$, $T_0$ consists of the matching edges inside the blocks, and the two sides of the construction give a bipartition of $Q[T_0]$. The color-class candidate has at least $|T_0|/2=pK$ edges and is therefore optimal. Like the candidate of Theorem~\ref{thm:outside}, it can only improve the output.

\subsection{Chains of complete bipartite graphs and the coverage}\label{sec:chains}
\begin{proposition}\label{prop:chain}
Take $p$ disjoint copies of $K_{d,d}$ and join consecutive copies by replacing an edge $a_1-b_1$ of one copy and an edge $a_2-b_2$ of the next by the edges $a_1-b_2$ and $a_2-b_1$, where $a_1$ and $a_2$ lie on the same side of the bipartition and the replaced edges inside every copy are vertex-disjoint. For every $p$, the algorithm has $\mu>1/22$ on the resulting graph.
\end{proposition}

\begin{proof}
If $V(G)$ is eligible, then $\mu=1$. This fails for long chains: before the replacements the adjacency matrix has $p$ eigenvalues $-d$, and the replacements change it by a matrix with absolute row sums at most $2$, so at least $p$ eigenvalues of $A_G$ are at most $-d+2$ and at least $p$ diagonal entries are below $-b/2$, since the off-diagonal part has norm at most $b/4$; hence~\eqref{eq:cap} fails when $(20\ell)^p>(2dp)^5$. Otherwise, every set $N_2[v]$ meets at most five copies, since every vertex has neighbors in at most one other copy. Before the replacements, the adjacency matrix of the subgraph induced by $N_2[v]$ is that of a disjoint union of at most five complete bipartite graphs, with at most five negative eigenvalues; the replacements change it by a matrix of norm at most $2<b/4$, so $G[N_2[v]]$ has at most five eigenvalues below $-b/4$ by the min--max principle, and every ball is eligible. Incompatible centers are at distance at most $5$, so they lie in at most eleven copies and $|\Gamma_i|\le22d$. Every edge $u-v$ lies in the balls centered at the $d+1$ vertices of $N[u]$, so $\mu\ge(d+1)/(22d)>1/22$.
\end{proof}

\paragraph{Graphs with small coverage.} For all sufficiently large $d$ there are connected $d$-regular graphs with $\mu\le2/d$. Let $G_0$ be the bipartite graph on two copies of $\mathbb Z/2^{d+1}\mathbb Z$ in which $x$ on the left is adjacent to $x+2^i$ on the right for $0\le i<d$. The shifts $1$ and $2$ make $G_0$ connected. The differences $2^i-2^j$ with $i\ne j$ are different integers of absolute value less than $2^d$, as their sign, their absolute value and the largest power of $2$ dividing them determine $i$ and $j$, so they are different modulo $2^{d+1}$, and $G_0$ has no four-cycles. Join sufficiently many copies of $G_0$ as in Proposition~\ref{prop:chain}, replacing edges of shift $4$, so that the cycles formed by the shifts $1$ and $2$ remain. The graph is simple, bipartite and connected, and no four-cycle passes between consecutive copies, since it would have to use both new edges and the two replaced edges. For sufficiently many copies $V(G)$ is not eligible, since every copy of $G_0$ has the eigenvalue $-d$. Every set $N_2[v]$ induces a tree with $d^2$ edges, whose adjacency matrix is the sum of those of the star at $v$ and of a disjoint union of stars, with operator norm at most $\sqrt d+\sqrt{d-1}<b/4$ for all sufficiently large $d$; so every ball is eligible. Every $\Gamma_i$ contains the $d^2+1$ indices of the centers in its ball, and averaging the coverage over the edges gives
\[
\mu\le\frac1m\sum_{i\in I}\frac{d^2}{|\Gamma_i|}\le\frac2d.
\]
This bounds the coverage only; it does not show that the algorithm returns a small induced matching on these graphs.

\subsection{Constant-fraction witnesses}\label{sec:witness}
The search of Lemma~\ref{lem:local} is applied to eligible regions only. A vector of the same kind for the whole graph that carries a constant fraction of the maximum cannot be computed in randomized polynomial time unless $\mathrm{NP}=\mathrm{RP}$:

\begin{theorem}\label{thm:witness}
Fix constants $\lambda\ge1$, $K>0$ and $d_0$. Suppose that a randomized polynomial-time algorithm produces, for every $d$-regular graph $G$ with $d\ge d_0$, with probability at least $2/3$, a vector $x\in\mathbb R^{V(G)}$ with
\[
0\le x\le\mathbf1,\qquad\mathbf1^{\mathsf T}x=2k,\qquad k\ge\frac{\operatorname{mim}(G)}\lambda,\qquad x^{\mathsf T}A_Gx\le\frac{Kdk}{\log^2(2d-2)}.
\]
Then $\mathrm{NP}=\mathrm{RP}$. The same holds for an inverse-polynomial success probability, and $x$ need not come from a fractional matching.
\end{theorem}

\begin{proof}
The hardness result of Trevisan~\cite{Trevisan2001} for the maximum independent set problem on graphs of bounded degree gives, for every constant $g$, a fixed maximum degree $\Delta$ and a deterministic polynomial-time reduction from an NP-complete problem to the problem of distinguishing graphs $X$ of maximum degree at most $\Delta$ with $\alpha(X)\ge Y$ from those with $\alpha(X)<Y/g$. Choose $g>8\lambda$; we may assume that $\lambda$ and $K$ are integers.

\emph{Regular instances.} For a graph $X$ of maximum degree at most $\Delta$, take $2\Delta$ copies of $X$, indexed by $(0,i)$ and $(1,i)$ for $i\in\mathbb Z/\Delta\mathbb Z$, and join every vertex $v$ of the copy $(0,i)$ to its copies in $(1,i+j)$ for $0\le j<\Delta-\deg_X(v)$. The resulting simple graph $X'$ is $\Delta$-regular. Repeating an independent set of $X$ in all copies $(0,i)$ gives $\alpha(X')\ge\Delta\alpha(X)$, and the restriction of an independent set of $X'$ to a copy where it is largest loses at most the factor $2\Delta$.

\emph{Large degree.} Replace every vertex $v$ of $X'$ by a set $W_v$ of $2t$ vertices carrying a perfect matching, and join $W_u$ and $W_v$ completely for every edge $u-v$ of $X'$. The resulting graph $G$ is $d$-regular with $d=2t\Delta+1$, and $\operatorname{mim}(G)=t\,\alpha(X')$. Indeed, the matching edges inside the sets $W_v$ for the vertices $v$ of an independent set of $X'$ form an induced matching. Conversely, choose an endpoint of every edge of an induced matching of $G$. The sets $W_v$ that contain chosen endpoints form an independent set of $X'$, since the vertices of two adjacent sets are adjacent. A set $W_v$ contains at most $t$ chosen endpoints of edges inside $W_v$, and if it contains the chosen endpoint of an edge leaving $W_v$, it contains no other chosen endpoint, since the other edge would conflict with that one.

\emph{Decoding.} Let $q=|V(X')|$ and $\varepsilon=1/(2\lambda(\Delta+1))$, and fix $t$ so large that $d\ge d_0$ and $K(2\Delta+1)\le2\varepsilon^2\log^2(2d-2)$; $t$ does not depend on the input. For a successful vector $x$, let $z_v=(2t)^{-1}\sum_{w\in W_v}x_w$. Then $0\le z_v\le1$ and $\sum_vz_v=k/t\ge\alpha(X')/\lambda\ge q/(\lambda(\Delta+1))=2\varepsilon q$. The set $P_\varepsilon=\{v:z_v\ge\varepsilon\}$ has at least $k/(2t)$ elements, since the vertices outside it carry mass at most $\varepsilon q\le k/(2t)$. Every edge of $X'$ inside $P_\varepsilon$ contributes at least $8t^2\varepsilon^2$ to $x^{\mathsf T}A_Gx$, counting both orders of its endpoints, so, as $d\le t(2\Delta+1)$,
\[
|E(X'[P_\varepsilon])|\le\frac{Kdk}{8t^2\varepsilon^2\log^2(2d-2)}\le\frac k{4t}.
\]
Deleting one endpoint of every such edge leaves an independent set of $X'$ with at least $k/(4t)\ge\alpha(X')/(4\lambda)$ vertices, and its largest restriction to a copy of $X$ has at least $\alpha(X)/(8\lambda)$ vertices.

\emph{Decision.} Accept if the decoded set is independent in $X$ and has at least $Y/g$ vertices. No instance with $\alpha(X)<Y/g$ is accepted, even for a malformed vector, and an instance with $\alpha(X)\ge Y$ is accepted whenever the vector is successful, since $Y/(8\lambda)>Y/g$; repetition handles an inverse-polynomial success probability. So an NP-hard problem lies in $\mathrm{RP}$, and $\mathrm{NP}=\mathrm{RP}$.
\end{proof}

\begin{corollary}\label{cor:residual}
Theorem~\ref{thm:witness} applies to computing, for the whole graph, a point $y\in\mathcal P_k$ with $k\ge\operatorname{mim}(G)/\lambda$ that satisfies~\eqref{eq:energy} with $A=A_G$, and to computing, with probability at least $2/3$, an induced subgraph of maximum degree $O(d/\log^2D)$ that contains a constant fraction of the edges of a maximum induced matching.
\end{corollary}

\begin{proof}
In the first case take $x=By$ and use $b\le d/\log^2D$. In the second case take a maximal matching of the induced subgraph, with $k$ edges; $k$ is at least half the number of edges of the maximum induced matching in the subgraph, and the indicator vector $x$ of its endpoints satisfies $x^{\mathsf T}A_Gx\le2k\Delta'$, where $\Delta'$ is the maximum degree of the subgraph, since the subgraph is induced.
\end{proof}

The induced matching required in the uniform statement can be much smaller than a constant fraction of the maximum, and Theorem~\ref{thm:witness} does not exclude a polynomial-time reduction that produces such an induced matching directly. The approximation of the minimum weighted edge dominating set problem is available with $\rho=2$ in polynomial time, so it does not remove this obstruction.

\subsection{Vertex sampling and the whole conflict graph}\label{sec:trap}
Consider the following procedure. One call of the approximation on the instance for $S=E(G)$ gives an induced matching $J_E$, which is extended greedily to a maximal induced matching. In each of polynomially many trials, $t=\lceil8n/b\rceil$ vertices are drawn independently and uniformly with replacement, their open neighborhoods are removed, the vertices of degree larger than $b$ in the remaining induced subgraph are deleted, and the edges of $J_E$ that remain are extended greedily to a maximal induced matching of what remains; the largest induced matching is returned. More generally let $t\ge\gamma n\log^2D/d$ for a fixed $\gamma>0$, which holds for $t=\lceil8n/b\rceil$ with $\gamma=8/\log^22$. A vertex remains after the removal of the open neighborhoods with probability $(1-d/n)^t$, so the set $R$ of the remaining vertices satisfies
\[
\Pr[R\ne\varnothing]\le n(1-d/n)^t\le n\exp(-\gamma\log^2D).
\]
For $n=d^{O(1)}$, with probability tending to one every trial among polynomially many leaves no vertex, and a change of the constant $8$ only changes $\gamma$.

\begin{proposition}\label{prop:trap}
There are a deterministic polynomial-time factor-two approximation of the minimum weighted edge dominating set problem and bipartite $d$-regular graphs $G$ with $n=O(d^2)$ vertices for which the call on the instance for $S=E(G)$ returns a maximal induced matching $J_A$ with $\operatorname{mim}(G)/|J_A|=(d-1)/3$, and no exchange that deletes at most four edges of $J_A$ and adds edges gives a larger induced matching. With probability tending to one as $d$ grows, the procedure above returns $J_A$, so for every fixed $\kappa$ and $\rho=2$ the probability that it returns an induced matching within the factor $\kappa\rho\,\Psi(D)$ tends to zero.
\end{proposition}

\begin{proof}
Let $p=d-1$ and $N=8d$. Take three groups of $N$ indices of type $A$ and $p$ layers of $N$ indices of type $X$, and, with arithmetic modulo $N$, link the index $x=(j,i)$ of layer $j$, $0\le j<p$, to the triple $T(x)$ of the indices at the positions $i$, $i+j$ and $i+2j$ of the three groups. Every index of type $A$ is linked to one index of every layer, and two indices of different groups lie in at most one common triple, since their positions determine $j$ or $2j$, and $2p<N$.

Take two copies of this incidence graph, join corresponding vertices of type $A$ by a matching $J_A$ and corresponding vertices of type $X$ by a matching $J_X$, divide every layer of each copy into blocks of $d$ vertices, and add for every block $d-4$ new vertices of type $Y$, each adjacent to the whole block. The vertices of types $A$, $X$ and $Y$ have the degrees $p+1$, $3+1+(d-4)$ and $d$, the graph is bipartite, as exchanging the two sides of the bipartition in the second copy shows, and both matchings are induced. If an induced matching omits the edges of $J_A$ at the indices $W$, each of its other edges touches a vertex of type $X$ whose index $x$ satisfies $T(x)\subseteq W$, and at most one of its edges uses each such index, since the two copies are adjacent. Two triples together have at least five indices, so no exchange with $|W|\le4$ improves $J_A$. For an arbitrary $W$, counting incidences bounds the number of such indices by $p|W|/3$, so $\operatorname{mim}(G)=pN=|J_X|$, while $|J_A|=3N$.

\emph{The approximation.} For an edge $e=u-v$ of a bipartite $d$-regular graph, the edges that conflict with $e$ are the edges other than $e$ with an endpoint in $N(u)\cup N(v)$, a set of $2d$ vertices, and an edge has both endpoints in this set exactly when it is one of the $2d-1$ edges at $u$ or $v$ or the edge opposite to $e$ in a four-cycle through $e$. So the degree of $e$ in $Q$ is $2d(d-1)$ minus the number of four-cycles through $e$. In the construction these numbers are
\[
\begin{array}{c|cccc}
e&J_A&J_X&A-X&Y-X\\\hline
\text{four-cycles}&p&3&1&(d-1)(d-5)
\end{array}
\]
The first two come from the mirrored incidence edges; an edge of type $A-X$ lies only in its mirrored four-cycle, since two indices lie in at most one common triple and every index of type $A$ is linked to one index of every layer; and all four-cycles through an edge of type $Y-X$ lie in its complete bipartite block. Since $p$ differs from the other numbers and is smaller than $(d-1)(d-5)$, $J_A$ is a degree class of $Q$, and the only class of lower degree consists of the edges of type $Y-X$, which is not independent. So $J_A$ is the independent degree class of lowest degree. On inputs of the form of the instance of one call with heavy cost $2m_0+1$, where $m_0$ is the number of original vertices, the approximation recovers the original graph from the heavy edges, requires that no original vertex is isolated, checks the whole structure of the paths, and packs vertex-disjoint triangles greedily until none remains. If there are at least $m_0/4$ triangles, every vertex cover has at least $m_0/2$ vertices, since every triangle needs two, and the minimum cost of an edge dominating set equals the minimum size of a vertex cover. If moreover there is an independent degree class, the approximation returns the vertex cover complementary to the independent degree class of lowest degree, encoded by its edges of cost $1$ and all edges of cost $0$, of cost at most $m_0$. Whenever a check fails, it runs the factor-two algorithm of Fujito and Nagamochi~\cite{FujitoNagamochi2002}. On the constructed inputs $m_0=m$, and assigning every edge of $G$ to its endpoint on one side of the bipartition partitions the vertex set of $Q$ into $m/d$ cliques of size $d$; at most two vertices of every clique remain after the packing, so at least $(m-2m/d)/3\ge m/4$ triangles are packed. All checks pass, and the decoded output is $J_A$ for every labeling and every order of the triangles.

For $\rho=2$, the factor of $J_A$ divided by $\rho\,\Psi(D)$ is $(d-1)/(6\Psi(2d-2))\sim\log^2d/12$. The graphs have $n=O(d^2)$ vertices, so with probability tending to one all polynomially many trials leave no vertex, and $J_A$ is returned.
\end{proof}

\paragraph{The degree classes.} For every degree class of $Q$, the algorithm of Section~\ref{sec:polyalg} tests whether it is independent and keeps the largest independent class as an additional candidate. This preserves Theorem~\ref{thm:polymim}, and on the graphs of Proposition~\ref{prop:trap} it returns $J_X$, a maximum induced matching, since the count $3$ singles out $J_X$. These graphs exclude the vertex-sampling procedure above; other randomized procedures are not covered by them.

\subsection{A polynomial test for the hardness threshold}\label{sec:threshold}
Let $T_d=\Psi(D)/(8\mathrm e)$, the factor of Theorem~\ref{thm:psihard}, and let $t_d=3b/16$. For $d\ge4096$ we have $b\ge d/(\log_2d+2)^2>20$, by comparison at $d=4096$ and monotonicity. Since $(D^2+1)/(D+1)>D-1$, $\ell\ge\log D/\log2$, $\mathrm e<2.72$ and $\log2<0.694$,
\[
\frac{T_d}b\ge\frac{2d-3}{8\mathrm e\,d\log^22}>\frac3{16},
\]
so $t_d<T_d$. The algorithm uses the rational number $t_d$, so it never compares with $\mathrm e$ or a logarithm.

\begin{theorem}\label{thm:threshold}
Let $d\ge4096$ and let $G$ be a $d$-regular graph. The algorithm below computes, without calls of the approximation, an induced matching $J_0$ and a rational number $U\ge\operatorname{mim}(G)$. For every choice of random bits, its output $J$ satisfies $|J|\ge|J_0|$ and
\[
\frac{\operatorname{mim}(G)}{|J|}\le\min\Bigl\{A_d,\frac U{|J_0|}\Bigr\}.
\]
If $U\le t_d|J_0|$, a condition tested in polynomial time, then $\operatorname{mim}(G)/|J|<T_d$ for every choice of random bits. This holds when every connected component of $G$ passes the fine test or the path test below. If $\mu\ge1/22$ or $G$ satisfies the exception condition, then $U\le9\Psi(D)|J_0|$, so $\operatorname{mim}(G)/|J|\le9\Psi(D)$. The algorithm calls the approximation at most $2n$ times and runs in polynomial time for every choice of random bits.
\end{theorem}

\paragraph{The algorithm.} All deterministic steps break ties by a fixed rule.
\begin{enumerate}
\item Compute the candidate of Theorem~\ref{thm:outside}, the largest independent degree class of $Q$ (Section~\ref{sec:trap}), the color-class candidate of Section~\ref{sec:empty}, the candidates of the two spectral searches below and, for every connected component that passes the path test, the induced matching of the path computation.
\item In every connected component of $G$, take the largest restriction of these candidates to the component, and let $J_0$ be the union of these choices. Compute $U$ by~\eqref{eq:U}. If $U\le t_d|J_0|$, return $J_0$.
\item Otherwise run the $2n$ trials of Section~\ref{sec:polyalg} once. In every connected component, take the largest restriction of $J_0$ and of the outputs of the trials, unite these choices, extend the union greedily to a maximal induced matching and return it.
\end{enumerate}
No step repeats the trials until a test passes. In step~3 the bound $\operatorname{mim}(G)\le U$ remains valid, so the ratio $U/|J|$ can also be reported for the output.

\paragraph{Rounding by conflict weights.} Let $H$ be an induced subgraph of $G$ with adjacency matrix $A$ and incidence matrix $B$, let $k\ge1$, let $y\in\mathcal P_k$ as in Section~\ref{sec:local} and let $x=By$. For an edge $e$ with $y_e>0$, let $a_e$ be the sum of the values $y_f$ over the edges $f$ with $y_f>0$ that are equal to $e$ or conflict with $e$.

\begin{lemma}\label{lem:massround}
In polynomial time one can compute an induced matching of $H$ with at least
\[
\sum_{e:\,y_e>0}\frac{y_e}{a_e}\ge\frac{k^2}{x^{\mathsf T}Ax}
\]
edges.
\end{lemma}

\begin{proof}
While edges with $y_e>0$ remain, recompute the sums $a_e$ on the remaining edges, choose an edge $e$ with the smallest sum, and remove $e$ and the remaining edges that conflict with it. The current sum of $e$ is at most the current sum of every removed edge $f$, which is at most $a_f$. So every step removes edges $f$ with $\sum_fy_f/a_f\le1$, and the number of steps is at least $\sum_ey_e/a_e$. The chosen edges do not conflict, so they form an induced matching. By the Cauchy--Schwarz inequality, $k^2=(\sum_ey_e)^2\le\sum_e(y_e/a_e)\cdot\sum_ey_ea_e$. Finally $\sum_ey_ea_e\le x^{\mathsf T}Ax$, since all entries of $B^{\mathsf T}AB$ are non-negative, its diagonal entries are $2$, and $(B^{\mathsf T}AB)_{ef}\ge1$ for different conflicting edges $e$ and $f$.
\end{proof}

\paragraph{Two spectral searches.} For $\eta\in\{b,b/1024\}$ and a set $V'$ of vertices, compute the rational basis of Section~\ref{sec:local} for $A_{G[V']}$ with off-diagonal part of operator norm at most $\eta/4$, let $s$ be the number of diagonal entries below $-\eta/2$, and call $V'$ \emph{$\eta$-eligible} if $(20\ell)^s\le n^5$. For $\eta=b$ this is~\eqref{eq:cap}, and the \emph{coarse list} is the list $(V_i)_{i\in I}$ of Section~\ref{sec:polyalg}. For $\eta=b/1024$, the \emph{fine list} is formed by the same rule: $V(G)$ if it is $\eta$-eligible, and otherwise the $\eta$-eligible sets $N_2[v]$. A connected component of $G$ \emph{passes the fine test} if its vertex set is $(b/1024)$-eligible. By the min--max principle, as in Section~\ref{sec:polyalg}, this holds if its adjacency matrix has at most five eigenvalues below $-b/4096$. The numbers $n$, $d$ and $\ell$ are those of $G$ throughout.

\begin{lemma}\label{lem:twosearch}
For every $\eta$-eligible set $V'$, with $H=G[V']$, an induced matching $J_H$ of $H$ with $\operatorname{mim}(H)\le F(\eta)|J_H|$, where $F(\eta)=2+3\eta/2+3b/4096$, can be computed in polynomial time. The factors $F_c=F(b)$ and $F_f=F(b/1024)$ satisfy
\begin{equation}\label{eq:twofactors}
F_c<1.601\,b,\qquad F_f=2+\frac{9b}{4096}<0.103\,b<t_d.
\end{equation}
\end{lemma}

\begin{proof}
Let $A=A_H$, number the counted basis vectors $u_1,\dots,u_s$, let $-h_j$ be their diagonal entries, so that $0<h_j\le d$, and let
\[
A'=A+\sum_{j=1}^sh_ju_ju_j^{\mathsf T}+\tfrac34\eta I.
\]
In the basis, $A+\sum_jh_ju_ju_j^{\mathsf T}$ has the diagonal entries $0$ at the counted positions and at least $-\eta/2$ elsewhere, and its off-diagonal part has norm at most $\eta/4$. Hence $0\preceq A'\preceq(d+\eta)I\preceq2dI$. For every $k$ with $\mathcal P_k\ne\varnothing$, take the rational list of guesses of Section~\ref{sec:local} with $64\ell$ in place of $\ell$, and for every guess $z$ minimize the convex function
\[
g_z(x)=x^{\mathsf T}A'x-2\sum_jh_jz_ju_j^{\mathsf T}x+\sum_jh_jz_j^2,\qquad x=By,\quad y\in\mathcal P_k,
\]
with additive error $bk/4096$. Apply Lemma~\ref{lem:massround} to every point obtained, and let $J_H$ be the largest induced matching found, or the empty set.

Let $k=\operatorname{mim}(H)>0$ and let $x^*$ be the vector of the endpoints of a maximum induced matching, so that $\|x^*\|_2^2=(x^*)^{\mathsf T}Ax^*=2k$. Some guess $z$ satisfies $\sum_j(u_j^{\mathsf T}x^*-z_j)^2\le2k/(64\ell)^2$. Since
\[
g_z(x)-x^{\mathsf T}Ax=\tfrac34\eta\|x\|_2^2+\sum_jh_j(u_j^{\mathsf T}x-z_j)^2\ge0,
\]
the point $x$ obtained for this guess satisfies
\[
x^{\mathsf T}Ax\le g_z(x^*)+\frac{bk}{4096}\le\Bigl(2+\frac{3\eta}2\Bigr)k+\frac{2dk}{4096\,\ell^2}+\frac{bk}{4096}=F(\eta)\,k,
\]
and Lemma~\ref{lem:massround} gives an induced matching with at least $k/F(\eta)$ edges. The bounds~\eqref{eq:twofactors} follow from $b>20$.

The list of guesses has at most $(20\cdot64\ell)^s\le(20\ell)^{2s}\le n^{10}$ entries, since $20\ell\ge64$. For $\eta=b/1024$, the rotations of Section~\ref{sec:local} run until the off-diagonal Frobenius norm is at most $\eta/4$, with a mesh of step $1/\lceil64nd/\eta\rceil$. An entry $p$ with $|p|>\eta/(4n)$ is reduced to at most $\eta/(16n)<|p|/2$, so polynomially many rotations suffice. In the convex minimization, $A'\preceq2dI$ gives $g_{t+1}\le(1-\gamma_t)g_t+16dk\gamma_t^2$, hence $g_t\le64dk/(t+2)$, and $2^{18}\ell^2$ iterations reach the error $bk/4096$. The bit lengths stay polynomial as in Section~\ref{sec:local}.
\end{proof}

\paragraph{A path of pieces.} For a connected component $C$ of $G$, delete the edges of $C$ that lie on no four-cycle of $C$, call the connected components of the remaining graph the \emph{pieces} of $C$, and put the deleted edges back. The component \emph{passes the path test} if three conditions hold: the graph on the pieces, in which two pieces are adjacent when an edge joins them, is a path, possibly with a single vertex; at most two edges join two consecutive pieces; and no piece contains three edges that form an induced matching. The test takes polynomial time, by listing the four-cycles and the triples of edges.

Number the pieces along the path, and let layer $i$ consist of the edges with both endpoints in piece $i$ and the edges between pieces $i$ and $i+1$. An induced matching has at most four edges in every layer. Edges of layers $i$ and $j$ with $j\ge i+3$ do not conflict, since their endpoints lie in pieces that are neither equal nor adjacent. For induced matchings $c'$ and $c$ with at most four edges in the layers $i-1$ and $i$, let $\mathrm{val}_i(c',c)$ be the largest number of edges of an induced matching of the layers $1,\dots,i$ whose parts in these two layers are $c'$ and $c$. With two empty layers before layer~$1$ and the value $-\infty$ for impossible states,
\[
\mathrm{val}_i(c',c)=|c|+\max_{c''}\mathrm{val}_{i-1}(c'',c'),
\]
where $c''$ ranges over the induced matchings with at most four edges in layer $i-2$ such that $c''\cup c'\cup c$ is an induced matching. Every conflict lies within three consecutive layers, so the recursion and backtracking give a maximum induced matching $J^{\mathrm{opt}}_C$ of $C$. A layer has $O((m+1)^4)$ choices, so the computation takes polynomial time.

\begin{proposition}\label{prop:pathexact}
Every connected component of the graphs of Proposition~\ref{prop:chain} and of the graph $G_0$ of Section~\ref{sec:empty} passes the path test, so the path computation gives a maximum induced matching of it.
\end{proposition}

\begin{proof}
In a graph of Proposition~\ref{prop:chain}, the two edges between consecutive copies form an edge cut, so a cycle through one of them uses both. A four-cycle through both would also use the two replaced edges, which are not in the graph. So no edge between copies lies on a four-cycle. Inside a copy the graph is $K_{d,d}$ minus at most two disjoint edges. It is connected, and each of its edges $u-v$ lies on a four-cycle $u-v-u'-v'-u$, where $u'$ and $v'$ are vertices on the sides of $u$ and $v$ that meet no replaced edge. So the pieces are the copies, they form a path, and two edges join consecutive pieces. Three edges inside a copy do not form an induced matching: the endpoint of the first one on one side would have to be nonadjacent to the endpoints of the two others on the other side, while it meets at most one replaced edge.

In a component of $G_0$, every edge lies in the complete bipartite graph between two blocks with $t\ge2$ vertices, hence on a four-cycle, so the component is a single piece. Let $x_1-y_1$, $x_2-y_2$ and $x_3-y_3$ be edges with $x_1,x_2,x_3$ in left blocks. If they form an induced matching, then $y_2$ and $y_3$ are not adjacent to $x_1$, so both lie in the right block with the index of the block of $x_1$. Then $y_2$ and $y_3$ have the same neighbors, so $x_2-y_3$ is an edge, and the second and third edges conflict. So no three edges form an induced matching.
\end{proof}

\paragraph{The upper bound.} For each of the two lists, let $J_i$ be the induced matching of Lemma~\ref{lem:twosearch} on $V_i$ and give the index $i$ the weight $|J_i|/|\Gamma_i|$. While an index remains, choose one of largest weight and remove it and the remaining indices incompatible with it; the removed indices lie in $\Gamma_i$, so their weights sum to at most $|J_i|$. The chosen regions are pairwise compatible, so the union of their matchings is an induced matching, which is a candidate. Hence
\begin{equation}\label{eq:weightnew}
|J_0|\ge\sum_i\frac{|J_i|}{|\Gamma_i|}
\end{equation}
for each list. The induced matchings $J_H$ of Lemma~\ref{lem:twosearch} for the components $H$ that pass the fine test are further candidates. For a set $S$ of edges write $y(S)=\sum_{e\in S}y_e$. For an edge $g$ let $L_g$ be the set of the edges meeting $g$, including $g$. Group the vertices into classes by equality of their open neighborhoods; every class is independent, and two classes $X$ and $Y$ joined by an edge induce a complete bipartite graph with edge set $E(X,Y)$. Let $\mathcal Y$ be the set of the vectors $y\ge0$ in $\mathbb R^{E(G)}$ with the following constraints: $y(L_g)\le1$ for every edge $g$; $y(E(X,Y))\le1$ for every two classes $X$ and $Y$ joined by an edge; $y(E(H))\le F(\eta)|J_H|$ for every set of the two lists and every component that passes the fine test, where $H$ is the induced subgraph and $F(\eta)$ the factor of its search; and $y(E(C))\le|J^{\mathrm{opt}}_C|$ for every component $C$ that passes the path test. Let
\begin{equation}\label{eq:U}
U=\max_{y\in\mathcal Y}y(E(G)).
\end{equation}
The indicator vector of every induced matching lies in $\mathcal Y$: two edges meeting the same edge conflict, a complete bipartite graph contains at most one edge of an induced matching, and the restriction of an induced matching to an induced subgraph is an induced matching of the subgraph. Hence $\operatorname{mim}(G)\le U$. The number $U$ is the optimum of a rational linear program with polynomially many constraints of polynomial bit length.

\begin{proof}[Proof of Theorem~\ref{thm:threshold}]
Edges of different components do not conflict, so $J_0$ and the output $J$ are induced matchings with $|J|\ge|J_0|$, and $|J_0|$ is at least the size of every candidate, in particular of the candidate of Theorem~\ref{thm:outside}. This gives the bound with $A_d$, and $\operatorname{mim}(G)\le U$ gives the other one. If $U\le t_d|J_0|$, then $\operatorname{mim}(G)/|J|\le t_d<T_d$. If every component $C$ passes the fine test or the path test, then every $y\in\mathcal Y$ satisfies $y(E(C))\le F_f|J_0\cap E(C)|$, since $J_0\cap E(C)$ is at least as large as $J_H$ for $H=C$ and as $J^{\mathrm{opt}}_C$, and $F_f\ge1$. Summing over the components gives $U\le F_f|J_0|<t_d|J_0|$.

For either list, let $w_e$ be the coverage defined by its regions as in~\eqref{eq:mu}, and let $F$ be its factor. For every $y\in\mathcal Y$, double counting and~\eqref{eq:weightnew} give
\begin{equation}\label{eq:massnew}
\sum_ew_ey_e=\sum_i\frac{y(E(G[V_i]))}{|\Gamma_i|}\le F\sum_i\frac{|J_i|}{|\Gamma_i|}\le F|J_0|.
\end{equation}
For the coarse list, $w_e=\operatorname{cov}(e)$. If $\mu\ge1/22$, applying~\eqref{eq:massnew} to a maximizer gives $U\le22F_c|J_0|$. Under the exception condition, take a maximal matching $M$ of the edges with coverage below $1/11$. Each of these edges lies in a set $L_g$ with $g\in M$, so a maximizer puts mass at most $|M|\le n/(2\ell^2)$ on them. If $U>n/\ell^2$, more than half of the mass lies on edges with coverage at least $1/11$, which again gives $U\le22F_c|J_0|$. Otherwise $U\le n/\ell^2\le4b|J_0|$, since $|J_0|\ge144m/(193d^2)\ge n/(4d)$. In both cases $U/|J_0|\le22F_c<35.3\,b<9\Psi(D)$, since $4b\le\Psi(D)$.

Only the trials call the approximation, at most $2n$ times. The other steps are deterministic and take polynomial time, by Lemmas~\ref{lem:massround} and~\ref{lem:twosearch}, the path computation and linear programming.
\end{proof}

\begin{corollary}\label{cor:finecov}
Let $w^f_e$ be the coverage of the fine list and $\tau_f=F_f/t_d$. If $w^f_e\ge\tau_f$ for every edge $e$, then $U\le t_d|J_0|$; this holds when $b\ge320$ and $w^f_e\ge1/22$ for every edge $e$. For every $d\ge4096$, $U\le t_d|J_0|$ also holds when the edges $e$ with $w^f_e<2\tau_f$ form a graph whose maximum matchings have at most $3n/(86\ell^2)$ edges.
\end{corollary}

\begin{proof}
The first statement is~\eqref{eq:massnew} with $F=F_f$. For $b\ge320$, $22F_f/b\le44/320+198/4096<3/16$, so $\tau_f<1/22$. For the last statement, a maximizer puts mass at most $3n/(86\ell^2)$ on the edges with $w^f_e<2\tau_f$, as in the proof of Theorem~\ref{thm:threshold}. If $U\le3n/(43\ell^2)$, then $U\le t_d|J_0|$, since $3n/(43\ell^2)<t_d\cdot144m/(193d^2)\le t_d|J_0|$. Otherwise more than half of the mass lies on edges with $w^f_e\ge2\tau_f$, and~\eqref{eq:massnew} gives $\tau_fU\le F_f|J_0|$.
\end{proof}

\paragraph{Examples.} On $G_0$ of Section~\ref{sec:empty}, every component passes the path test by Proposition~\ref{prop:pathexact}, so $U=|J_0|=\operatorname{mim}(G_0)$. On $G_1$, the color-class candidate gives $|J_0|=n/4=\operatorname{mim}(G_1)$. Summing the constraints for the sets $L_g$ gives $(2d-1)U\le m$, since every edge lies in exactly $2d-1$ of these sets, so $U/|J_0|\le2d/(2d-1)<t_d$. So the test passes on both graphs, although $\mu=0$ on both. At $d=4096$ we have $D=8190$ and $\ell=13$, and $T_d\approx4.6380$, $t_d\approx4.5444$, $F_f\approx2.0533$ and $A_d\approx2745.22$.

\subsection{One coefficient for the two degree parameters}\label{sec:joint}
Let $k=1/\mathrm e$ and
\[
R_d^-=k\,\frac d{\log^2d},\qquad R_d^+=k\,\Psi(D).
\]
For $d\ge4096$ we have $D>d$ and $D-1<(D^2+1)/(D+1)<D<2d$, so
\[
1<\Bigl(2-\frac3d\Bigr)\Bigl(1+\frac{\log2}{\log d}\Bigr)^{-2}<\frac{R_d^+}{R_d^-}<2,
\]
and $R_d^+/R_d^-\to2$.

\paragraph{Randomized reductions.} A reduction from the regular bipartite Unique Games problem of Section~\ref{sec:psihard} to MIM on a class of $d$-regular graphs runs in polynomial time on every random tape and outputs graphs of the class. It comes with thresholds $Y$ and $Z$, computable from the instance, such that every $\mathsf{YES}$ instance gives a graph with $\operatorname{mim}\ge Y$ on every run, every $\mathsf{NO}$ instance gives a graph with $\operatorname{mim}<Z$ with probability at least $11/12$, and $Y/Z$ is larger than a given factor. Approximating MIM within this factor is then \emph{UG-hard on the class}. As in the proof of Theorem~\ref{thm:psihard}, under the Unique Games Conjecture an approximation within the factor that succeeds with probability at least $2/3$ on every graph of the class gives $\mathrm{NP}=\mathrm{RP}$.

\begin{theorem}\label{thm:joint}
Let $\mathcal C_d$ be the class of the $d$-regular graphs that pass the class test below, which takes polynomial time.
\begin{enumerate}
\item For every $d\ge4096$, a deterministic polynomial-time algorithm returns, for every $G\in\mathcal C_d$, an induced matching with at least $\operatorname{mim}(G)/R_d^+$ edges.
\item For every fixed $d\ge\lceil\mathrm e^{64}\rceil$, approximating MIM within $R_d^-$ is UG-hard on $\mathcal C_d$, and hence on all $d$-regular graphs.
\end{enumerate}
So, under the Unique Games Conjecture and $\mathrm{NP}\ne\mathrm{RP}$, for every fixed $d\ge\lceil\mathrm e^{64}\rceil$ no polynomial-time algorithm approximates MIM within $R_d^-$ with probability at least $2/3$ on every graph of $\mathcal C_d$, and for every $d\ge4096$ approximating MIM within $R_d^+$ on $\mathcal C_d$ is not UG-hard.
\end{theorem}

Whether a polynomial-time algorithm approximates MIM within $R_d^+$ on all $d$-regular graphs is left open.

\paragraph{The class test.} Let $t_d^+=38b/25$. Then $t_d^+<R_d^+$, since $R_d^+/b\ge(2-3/d)/(\mathrm e\log^22)>38/25$ by $\mathrm e<2.72$ and $\log2<0.694$. Given only $G$, do the following; if a check fails, $G\notin\mathcal C_d$.
\begin{enumerate}
\item Group the vertices by equal open neighborhoods. Let $W_1,\dots,W_h$ be the classes with at least two vertices and $W$ their union. Check that $W$ is independent, and let $G'=G-W$.
\item In every connected component of $G'$ with more than two vertices, call the vertices of degree $1$ leaves and the other vertices centers. In a component with two vertices, call one of them the center by a fixed rule. Check that no vertex of $G'$ is isolated, that every leaf is adjacent only to its center, and that every center has exactly one leaf. Let $X$ be the set of centers.
\item Keep the edges of $G'[X]$ that lie in a triangle of $G'[X]$. Check that every connected component of the kept graph with an edge is a clique. Let $a$ be the number of these cliques and $X_0$ the set of the other vertices of $X$. Check that $X_0\ne\varnothing$ and that $X_0$ is independent in $G'[X]$.
\item Let $U_{\mathrm{str}}=a+|X_0|+h$ and check that
\begin{equation}\label{eq:jointclass}
U_{\mathrm{str}}\le t_d^+|X_0|.
\end{equation}
\end{enumerate}
The class $\mathcal C_d$ consists of the graphs that pass all checks. The algorithm of Theorem~\ref{thm:joint}(1) returns the edges between the centers in $X_0$ and their leaves. The checks take polynomial time, by comparing rows of the adjacency matrix, computing connected components and listing triangles. The rule for components with two vertices only chooses which endpoint of an isolated edge is a center.

\begin{proof}[Proof of Theorem~\ref{thm:joint}(1)]
The returned edges form an induced matching, since $X_0$ is independent and every leaf is adjacent in $G'$ only to its center. Let $J$ be an induced matching of $G$. Choose a center from each edge of $J$ that meets $X$. The chosen centers are distinct and pairwise nonadjacent, so they form an independent set of $G'[X]$, which has at most one vertex in each clique. Hence at most $a+|X_0|$ edges of $J$ meet $X$. Every other edge of $J$ meets $W$, since leaves are adjacent in $G'$ only to centers and $W$ is independent. At most one edge of $J$ meets each class $W_i$, since two disjoint edges that meet $W_i$ have adjacent endpoints, the vertices of $W_i$ having the same neighbors. Hence $\operatorname{mim}(G)\le U_{\mathrm{str}}$, and~\eqref{eq:jointclass} gives $\operatorname{mim}(G)/|X_0|\le t_d^+<R_d^+$.

If a reduction with $Y/Z>R_d^+$ had all its outputs in $\mathcal C_d$, this matching would have more than $Z$ edges on every $\mathsf{YES}$ output and fewer than $Z$ edges on every $\mathsf{NO}$ output where the reduction succeeds. The decision argument in the proof of Theorem~\ref{thm:psihard} would then give $\mathrm{NP}=\mathrm{RP}$ under the Unique Games Conjecture.
\end{proof}

Part~(2) is proved in Section~\ref{sec:jointhard}.

\paragraph{A certificate from simple bounds.} For a connected component $C$ of $G$ with $v$ vertices let
\[
U_v=\min\Bigl\{\Bigl\lfloor\frac{vd}{2(2d-1)}\Bigr\rfloor,\Bigl\lfloor\frac{v-d+1}2\Bigr\rfloor\Bigr\}.
\]
Then $\operatorname{mim}(C)\le U_v$. The first bound counts the disjoint sets of $2d-1$ edges that meet the edges of an induced matching. The second holds since an endpoint of an induced matching with $s$ edges has $d$ neighbors and is nonadjacent to the $2s-2$ endpoints of the other edges. The \emph{greedy candidate} takes compatible edges whose endpoints have at least $\lfloor d/2\rfloor$ common neighbors, and then extends greedily without this condition. Write $D=2^jy$ with $1\le y<2$, and let $\lambda$ be $j$ times the value of the right side of
\[
\log x\le2\sum_{i=0}^{11}\frac{a^{2i+1}}{2i+1}+\frac{2a^{25}}{25(1-a^2)},\qquad a=\frac{x-1}{x+1},
\]
for $x=2$, plus its value for $x=y$, so that $\lambda\ge\log D$. Since $\mathrm e\le2.71828183$, by the series of $\mathrm e$ up to $1/12!$ and the tail bound $14/(13\cdot13!)$, the rational number $R_*=(D^2+1)/(2.71828183\,(D+1)\lambda^2)$ satisfies $R_*\le R_d^+$. In each component take the greedy candidate, and also the candidate of Theorem~\ref{thm:outside} for the component if $U_v$ is larger than $R_*$ times the size of the greedy candidate. Keep the larger one, unite these choices into $J$ and let $U=\sum U_v$. Then
\[
\frac{\operatorname{mim}(G)}{|J|}\le B_*=\min\Bigl\{\frac U{|J|},A_d\Bigr\},
\]
and if $B_*\le R_*$, the factor $R_d^+$ holds for this input. This computation is deterministic, makes no call of the approximation and uses no spectral search. The test need not pass on all inputs. The program \texttt{experiments/regular\_mim.py} implements it.

\paragraph{The final algorithm.} On a $d$-regular graph $G$ with $d\ge4096$:
\begin{enumerate}
\item Run steps~1 to~3 of the class test on $G$ and on every connected component. For every such graph $H$ on which these steps pass, keep the returned edges as a candidate and the bound $U_{\mathrm{str}}(H)$, also when~\eqref{eq:jointclass} fails. Keep all deterministic candidates of Theorem~\ref{thm:threshold}, the greedy candidate and, for every component, the candidate of Theorem~\ref{thm:outside}.
\item Run the coarse spectral search on every connected component. Run a third search with $\eta=b/32$ on every component and on the list formed by the rule of Section~\ref{sec:polyalg} with this $\eta$, and choose compatible regions as for~\eqref{eq:weightnew}. Its factor is $F_m=F(b/32)=2+195b/4096$.
\item Add to the constraints of~\eqref{eq:U} the constraint $y(E(H))\le U_{\mathrm{str}}(H)$ for every graph $H$ kept in step~1, the constraint $y(E(H))\le F(\eta)|J_H|$ for every spectral computation of step~2, and the constraint $y(E(C))\le U_v$ for every component $C$ with $v$ vertices. Let $U_+$ be the maximum with these constraints, and let $J_+$ be the union, over the components, of the largest restriction of a deterministic candidate to the component.
\item If $U_+\le t_d^+|J_+|$, return $J_+$. Otherwise run the $2n$ trials of Section~\ref{sec:polyalg} once. In every component take the largest restriction of $J_+$ and of the outputs of the trials, unite these choices, extend the union greedily and return it.
\end{enumerate}

\begin{proposition}\label{prop:jointfinal}
On every $d$-regular graph $G$ with $d\ge4096$, the final algorithm runs in polynomial time for every choice of random bits, calls the approximation at most $2n$ times, and returns an induced matching $J$ with
\[
\frac{\operatorname{mim}(G)}{|J|}\le\min\Bigl\{A_d,\frac{U_+}{|J|}\Bigr\}.
\]
If $U_+\le t_d^+|J_+|$, then $\operatorname{mim}(G)/|J|<R_d^+=\Psi(D)/\mathrm e$ for every choice of random bits. This test passes on $\mathcal C_d$ and on every graph with $U\le t_d|J_0|$. For $d\ge32768$ it also passes when $V(G)$ is eligible and when the list for $\eta=b/32$ has minimum coverage at least $1/22$.
\end{proposition}

\begin{proof}
Restricting an induced matching to an induced subgraph gives an induced matching of the subgraph. The proof of Theorem~\ref{thm:joint}(1) shows $\operatorname{mim}(H)\le U_{\mathrm{str}}(H)$ for every graph $H$ on which steps~1 to~3 pass, and $\operatorname{mim}(C)\le U_v$ for every component $C$. So all added constraints are valid, and $\operatorname{mim}(G)\le U_+\le U$. The output satisfies $|J|\ge|J_+|\ge|J_0|$, which gives the bound. If $U_+\le t_d^+|J_+|$, then $\operatorname{mim}(G)/|J|\le t_d^+<R_d^+$. On $\mathcal C_d$, the structural computation on $G$ gives $|J_+|\ge|X_0|$ and the constraint $y(E(G))\le U_{\mathrm{str}}$, so $U_+\le U_{\mathrm{str}}\le t_d^+|J_+|$. If $U\le t_d|J_0|$, then $U_+\le U\le t_d|J_0|\le t_d^+|J_+|$. For the third search, use the rotation mesh of Lemma~\ref{lem:twosearch} with $\eta=b/32$; the polynomial bounds are the same, and the added computations are deterministic.

For $d\ge32768$ we have $b\ge d/(\log_2d+2)^2>112$, so
\[
\frac{F_c}b\le\frac2{112}+\frac32+\frac3{4096}<\frac{38}{25},\qquad\frac{22F_m}b\le\frac{44}{112}+\frac{22\cdot195}{4096}<\frac{38}{25}.
\]
If $V(G)$ is eligible, the constraint for the region $V(G)$ gives $U_+\le F_c|J_+|$. If the list for $\eta=b/32$ has minimum coverage at least $1/22$, then~\eqref{eq:massnew} for this list gives $U_+\le22F_m|J_+|$.
\end{proof}

\begin{corollary}\label{cor:jointbigger}
Let $\mathcal A_d$ be the class of the $d$-regular graphs on which the test $U_+\le t_d^+|J_+|$ of Proposition~\ref{prop:jointfinal} passes, with fixed tie-breaking rules. Theorem~\ref{thm:joint} holds with $\mathcal A_d$ in place of $\mathcal C_d$.
\end{corollary}

\begin{proof}
On $\mathcal A_d$ the final algorithm reaches $R_d^+$ before any call of the approximation. Since $\mathcal C_d\subseteq\mathcal A_d$, the reductions for $R_d^-$ on $\mathcal C_d$ also have all their outputs in $\mathcal A_d$.
\end{proof}

\subsection{Summary of the guarantees}
The table concerns the final algorithm of Proposition~\ref{prop:jointfinal}, with $T_d=\Psi(D)/(8\mathrm e)$, $t_d=3b/16$, $t_d^+=38b/25$, $R_d^+=\Psi(D)/\mathrm e$ and the factors $F_c$ and $F_f$ of~\eqref{eq:twofactors}. All candidates are computed without knowing the optimum, and the tests do not need it. If several rows apply, the smallest bound holds. For $d\ge4096$ the following factors hold on every run.
\begin{center}
\renewcommand{\arraystretch}{1.3}
\begin{tabular}{@{}p{0.62\linewidth}p{0.3\linewidth}@{}}
\hline
Graph or condition & Factor at most\\
\hline
Every graph & $\min\{A_d,U_+/|J|\}$\\
$G\in\mathcal C_d$, or $U_+\le t_d^+|J_+|$ & $t_d^+<R_d^+$\\
$G\in\mathcal C^\circ_d$ of Section~\ref{sec:near} & $t\le\Psi(D)/(2\mathrm e)$\\
$d\ge32768$, and $V(G)$ is eligible or the list for $\eta=b/32$ has minimum coverage at least $1/22$ & $t_d^+<R_d^+$\\
$U\le t_d|J_0|$, or a condition of Corollary~\ref{cor:finecov} & $t_d<T_d$\\
Every component passes the fine test or the path test & $F_f<t_d$\\
Every component passes the path test, as in the graphs of Proposition~\ref{prop:chain} & $1$\\
$G_0$ and $G_1$ of Section~\ref{sec:empty} & $1$\\
Graphs of Proposition~\ref{prop:trap} & $1$\\
$V(G)$ is eligible & $F_c$\\
$\mu>0$ & $F_c/\mu$\\
$\mu\ge1/22$ or the exception condition & $22F_c<9\Psi(D)$\\
\hline
\end{tabular}
\end{center}
The randomized trials may give a larger induced matching, but the deterministic candidates alone give these bounds.

\paragraph{Hardness at the same coefficient.} The factor $R_d^-=d/(\mathrm e\log^2d)$ is UG-hard on all $d$-regular graphs for every fixed $d\ge4096$ (Corollary~\ref{cor:all4096}), and on $\mathcal C_d$ and $\mathcal A_d$ for every fixed $d\ge\lceil\mathrm e^{64}\rceil$ (Theorem~\ref{thm:joint} and Corollary~\ref{cor:jointbigger}). On the smaller class $\mathcal C^\circ_d$, the factor $\Psi(D)/(2\mathrm e)$ is reached and $(1-2/\lfloor\log d\rfloor)\Psi(D)/(2\mathrm e)$ is UG-hard for every fixed $d\ge\lceil\mathrm e^{64}\rceil$ (Theorem~\ref{thm:near}). The reductions allow a success probability $2/3$ of the approximation. At $d=4096$ the reduction of Corollary~\ref{cor:all4096} gives $Y/Z\approx21.9208$, while $R_d^-\approx21.7797$, $t_d^+\approx36.8398$, $R_d^+\approx37.1041$ and $A_d\approx2745.22$.

\paragraph{Finite checks.} The program \texttt{experiments/verify-extended.py} checks the local search of Theorem~\ref{thm:outside}, the greedy selection of regions behind~\eqref{eq:weightnew} and small versions of the graphs of Section~\ref{sec:empty}. The program \texttt{experiments/verify-polynomial.py} checks the probabilities of the priorities, the comparison of the coefficients for $4096\le d\le10^6$, examples of the rounding step and small versions of the constructions of Sections~\ref{sec:chains} and~\ref{sec:trap}. For the algorithm of Theorem~\ref{thm:threshold}, the inequalities of Lemma~\ref{lem:massround} were checked on all $1{,}099$ labeled simple graphs with one to five vertices, with three positive integer weight vectors for every nonempty edge set; the inequalities do not change when all weights are multiplied by the same number. The path computation was compared with exact optimization on every connected graph in this range that passes the path test and on twelve graphs of Proposition~\ref{prop:chain} with degrees four to six. The inequalities $T_d/b>3/16$, $22F_c<9\Psi(D)$ and $F_f<0.103\,b$ were checked for every integer $4096\le d\le10^6$, and so were $R_d^-<R_d^+$, $t_d^+<R_d^+$ and the gap in Corollary~\ref{cor:all4096}. The class test was run on $100$ randomly relabeled regular completions of small graphs with planted cliques and independent auxiliary vertices, at degrees $7$ to $14$, checking the counts and the induced matching property; condition~\eqref{eq:jointclass} was left out of these small tests. The checks supplement the proofs, and none of them implements the whole spectral search.

\subsection{Unique Games hardness in terms of the line-graph degree}\label{sec:psihard}
An $R$-approximation for MIM returns an induced matching with at least $\operatorname{mim}(H)/R$ edges on input $H$. We use the natural logarithm and the line-graph degree $D=2d-2$ as above, and write $\mathrm e=\exp(1)$.

\begin{theorem}\label{thm:psihard}
Let $d_0=4096$. For every fixed integer $d\ge d_0$, put $D=2d-2$. On simple $d$-regular graphs, MIM is UG-hard under randomized polynomial-time reductions within the factor
\begin{equation}\label{eq:psihard}
k_0\Psi(D)=\frac{D^2+1}{8\mathrm e\,(D+1)\log^2D},\qquad k_0=\frac1{8\mathrm e}.
\end{equation}
Every output of the reduction is $d$-regular, and its running time is polynomial on every random tape. Under the Unique Games Conjecture, a polynomial-time approximation within this factor that succeeds with probability at least $2/3$ on every input would imply $\mathrm{NP}=\mathrm{RP}$.
\end{theorem}

We use the pair distribution of Austrin, Khot and Safra~\cite[Section~3]{AustrinKhotSafra2011}. The sampling and degree estimates are written out to obtain a numerical coefficient for every degree $d\ge4096$. The reduction uses no edge domination oracle and no coverage test.

\paragraph{Parameters and the weighted test.} Fix $d$ and define integers $w,B$ and rational numbers $q,r,\beta,\varepsilon$ by
\begin{equation}\label{eq:psipar}
\begin{aligned}
&w=\lfloor\log d\rfloor,\quad B=\lceil2\mathrm e w\rceil+5,\quad q=\frac1{2w},\\
&r=\frac q{1-q}=\frac1{2w-1},\quad\beta=\frac{B-2}d,\quad\varepsilon=\frac{\beta^2}{100w}.
\end{aligned}
\end{equation}
Then $w\ge8$ and $0<\beta<1/2$, since $B-2\le2\mathrm e\log d+4<d/2$. These are constants for each fixed $d$. The thresholds for the final graph are
\begin{equation}\label{eq:psiYZ}
Y=\Bigl(\frac d{2w}-1\Bigr)n,\qquad Z=Bn,
\end{equation}
where $n$ is the number of vertices before private leaves are added.

We use the regular bipartite form of the Unique Games problem in~\cite[Conjecture~2.4 and Definition~2.5]{AustrinKhotSafra2011}. Let $U,V$ be the two sides and $[t]$ the label set. On an edge $a=u-v$ the label of $v$ must be $\pi_a$ of the label of $u$, where $\pi_a$ is a permutation. For a sufficiently small constant $\gamma>0$, the $\mathsf{YES}$ promise gives a labeling that satisfies every edge at some $V_0\subseteq V$ with $|V_0|\ge(1-\gamma)|V|$. Under the $\mathsf{NO}$ promise every labeling satisfies at most a $\gamma$ fraction of the edges. The alphabet is fixed for each choice of parameters.

The pair test has state space $\Omega=V\times\{0,1\}^t$ with distribution $\sigma=\operatorname{Unif}(V)\otimes\operatorname{Bern}(q)^{\otimes t}$. Choose a uniform $u\in U$ and two independent uniform edges $a=u-v$ and $a'=u-v'$ at $u$. At each coordinate, independently, choose $(X_i,Y_i)$ equal to $(1,0)$, $(0,1)$ or $(0,0)$ with probabilities $q$, $q$ and $1-2q$. Output
\[
A=(v,X\circ\pi_a^{-1}),\qquad A'=(v',Y\circ\pi_{a'}^{-1}),\qquad(x\circ\pi)_j=x_{\pi(j)}.
\]
Both marginals equal $\sigma$ by regularity, and the bit correlation is $-r$.

\begin{lemma}\label{lem:pairdirect}
For every sufficiently small $0<\gamma\le1/d$ the following hold. In the $\mathsf{YES}$ case some $S\subseteq\Omega$ has measure at least $q-1/d$, and no supported pair lies in $S\times S$. In the $\mathsf{NO}$ case every function $f:\Omega\to[0,1]$ with $\mathbb E_\sigma f=\beta$ satisfies
\[
\mathbb E[f(A)f(A')]\ge\beta^2\Bigl(\frac1{\mathrm e}-\frac1{100w}\Bigr).
\]
\end{lemma}

\begin{proof}
In the $\mathsf{YES}$ case use all $(v,x)$ with $v\in V_0$ and $x_{\mathrm{label}(v)}=1$. Their measure is at least $q(1-\gamma)$. If both states of a supported pair belonged to this set, the bit at the label of $u$ would equal one in both $X$ and $Y$, which the test forbids.

\paragraph{Soundness for fractional functions.} We spell out the extension of~\cite[Theorem~3.1]{AustrinKhotSafra2011} needed when a set contains only some copies of a state. Let $\Gamma_{-r}(b)$ be the probability that two standard normal variables with correlation $-r$ both exceed the level at which each one has upper tail probability $b$. For $f_v(x)=f(v,x)$ put $h_u(x)=\mathbb E_{a=u-v}f_v(x\circ\pi_a^{-1})$, with a uniform edge $a$ at $u$. Then
\[
\mathbb E[f(A)f(A')]=\mathbb E_u\mathbb E[h_u(X)h_u(Y)],\qquad\mathbb E_{u,X}h_u(X)=\beta.
\]
By~\cite[Theorem~2.11]{AustrinKhotSafra2011}, there are $\theta\in(0,1)$ and $\tau>0$ such that, if every coordinate influence of $T_\theta h_u$ is at most $\tau$, then
\[
\mathbb E[h_u(X)h_u(Y)]\ge\Gamma_{-r}(\mathbb E h_u)-\varepsilon/2.
\]
Here $T_\theta$ resamples each bit independently with probability $1-\theta$ from its marginal, and the influence of a bit is the expected conditional variance in that bit. The cited theorem applies to all functions with values in $[0,1]$.

\paragraph{Decoding influential coordinates.} Call $u$ exceptional if some coordinate of $T_\theta h_u$ has influence greater than $\tau$. We may decrease $\tau$ so that $0<\tau<1$. Give each exceptional $u$ a witnessing coordinate $i$ as its label, and label the other vertices of $U$ arbitrarily. The influence in a fixed coordinate is convex, since it is an average of squared differences times $q(1-q)$, and smoothing commutes with permutations of the coordinates. Thus for each exceptional $u$,
\[
\tau<\operatorname{Inf}_i(T_\theta h_u)\le\mathbb E_{a=u-v}\operatorname{Inf}_{\pi_a(i)}(T_\theta f_v).
\]
For each $v\in V$, form the list $L_v=\{j:\operatorname{Inf}_j(T_\theta f_v)\ge\tau/2\}$. Since influences are at most $1$, at least a $\tau/2$ fraction of the edges at each exceptional $u$ have $\pi_a(i)\in L_v$. By~\cite[Fact~2.8]{AustrinKhotSafra2011}, every list has length at most a constant $C\ge1$ that depends only on $\theta$ and $\tau$. Give each $v$ a uniform label from a nonempty list, and an arbitrary label otherwise. If at least an $\varepsilon/2$ fraction of the vertices of $U$ were exceptional, regularity would give an expected satisfied fraction of at least $(\varepsilon/2)(\tau/2)/C$.

Choose $0<\gamma<\min\{1/d,\varepsilon\tau/(4C)\}$. The $\mathsf{NO}$ promise forces the exceptional fraction below $\varepsilon/2$. Losing at most $1$ for each exceptional vertex and $\varepsilon/2$ for each other vertex, we obtain by convexity
\[
\mathbb E[f(A)f(A')]\ge\mathbb E_u\Gamma_{-r}(\mathbb E_Xh_u(X))-\varepsilon\ge\Gamma_{-r}(\beta)-\varepsilon.
\]
To see the convexity, let $\Phi$ be the standard normal distribution function. By symmetry, use the lower tails with the common level $\Phi^{-1}(b)$. Differentiating the two integration limits gives
\[
\Gamma'_{-r}(b)=2\Phi\Bigl(\sqrt{\frac{1+r}{1-r}}\,\Phi^{-1}(b)\Bigr),
\]
which is increasing on $(0,1)$.

\paragraph{The Gaussian constant.} Take $z>0$ with $\Pr[N(0,1)\ge z]=\beta$. Let $X_0,Y_0$ be independent standard normal variables, each conditioned to exceed $z$. Dividing the correlated density by the independent density and applying Jensen's inequality gives
\[
\frac{\Gamma_{-r}(\beta)}{\beta^2}=\frac1{\sqrt{1-r^2}}\,\mathbb E\exp\Bigl(-\frac{r^2(X_0^2+Y_0^2)+2rX_0Y_0}{2(1-r^2)}\Bigr)\ge\exp\Bigl(-\frac r{1-r}\,\mathbb EX_0^2\Bigr),
\]
where we used $\mathbb EX_0Y_0\le\mathbb EX_0^2$. For the standard normal density $\phi$, integration by parts gives
\[
\beta=\frac{\phi(z)}z-\int_z^\infty\frac{\phi(x)}{x^2}\,dx\ge\frac{\phi(z)}z-\frac\beta{z^2},\qquad\mathbb EX_0^2=1+\frac{z\phi(z)}\beta\le z^2+2.
\]
The normal tail bound $\beta\le\exp(-z^2/2)$ follows from Markov's inequality applied to $\exp(zN)$ for a standard normal variable $N$. Since $r/(1-r)=1/(2w-2)$,
\[
\frac r{1-r}\,\mathbb EX_0^2\le\frac{\log d-\log(B-2)+1}{w-1}<1,
\]
because $\log d<w+1$ and $\log(B-2)\ge\log(2\mathrm e w+3)>3$. Therefore $\Gamma_{-r}(\beta)\ge\beta^2/\mathrm e$, and subtracting $\varepsilon=\beta^2/(100w)$ proves the claim.
\end{proof}

\paragraph{From weighted pairs to a bounded-degree graph.} Let $s=|\Omega|$, and let $n$ be the least multiple of $2wd|V|(2w)^t$ that is at least $1000d^2(s+1)^2$. For each state $x$ make $n\sigma(x)$ original vertices, called copies of $x$. These counts, $\beta n$ and the sample size $M=(w-2)dn/(2w)$ are integers. Draw $M$ independent test pairs and choose a uniform copy of each of the two states independently, even if the two states coincide. Each endpoint is uniform on the $n$ vertices. Record the draws as edges, keeping loops and repetitions for now.

\begin{lemma}\label{lem:conflictsdirect}
The sampling followed by the deletion rule below produces a simple graph $F$ of maximum degree at most $d-1$. In the $\mathsf{YES}$ case $\alpha(F)\ge(q-1/d)n$ on every run. In the $\mathsf{NO}$ case $\alpha(F)<(\beta+1/d)n$ with probability at least $11/12$. Here $\alpha(F)$ is the maximum number of pairwise nonadjacent vertices of $F$.
\end{lemma}

\begin{proof}
First use the exact distribution. For a fixed set $S$ of $\beta n$ vertices, let $f(x)$ be the fraction of the copies of $x$ that lie in $S$. Then $\mathbb E_\sigma f=\beta$, and the probability that a draw has both endpoints in $S$ is exactly $\mathbb E[f(A)f(A')]$. In the $\mathsf{NO}$ case, Lemma~\ref{lem:pairdirect} and a union bound give
\[
\Pr[\text{some such }S\text{ contains no draw}]\le\binom n{\beta n}\exp(-M\beta^2c_w)\le\exp\Bigl(n\beta\Bigl[\log\frac{\mathrm e}\beta-\frac{M\beta c_w}n\Bigr]\Bigr),
\]
where $c_w=1/\mathrm e-1/(100w)$. The two terms can be compared without an asymptotic error. Since $B-2\ge2\mathrm e w+3$ and $\log d<w+1$,
\[
\log\frac{\mathrm e}\beta<w+2-\log(2\mathrm e w+3)<w-\frac95.
\]
Also
\[
\frac{M\beta c_w}n\ge(w-2)\Bigl(1+\frac3{2\mathrm e w}\Bigr)\Bigl(1-\frac{\mathrm e}{100w}\Bigr)=w-2+\Bigl(1-\frac2w\Bigr)\Bigl(\frac3{2\mathrm e}-\frac{\mathrm e}{100}-\frac3{200w}\Bigr)>w-2+\frac38,
\]
since the last parenthesis exceeds $1/2$ for $w\ge8$. Thus the probability above is at most $\exp(-7n\beta/40)<1/100$.

\paragraph{Controlling the degree.} Call a vertex bad if it receives a loop or its degree is at least $d$, counting loops twice. Half the sampled degree of a vertex is a sum of $M$ independent variables in $[0,1]$ with mean $(w-2)d/(2w)$. The multiplicative Chernoff bound with relative excess $2/(w-2)$ gives
\[
\Pr[\deg(v)\ge d]\le\exp\Bigl(-\frac{2d}{3w(w-2)}\Bigr)<\frac1{1000d},
\]
since $2d/(3w(w-2))>d/(3\log^2d)$, and $d/(3\log^2d)>\log(1000d)$ at $d=4096$ with the ratio of the two sides increasing for larger $d$. A single draw is a loop with probability at most
\[
\sum_{x\in\Omega}\frac{\Pr[A=A'=x]}{n\sigma(x)}\le\sum_{x\in\Omega}\frac{\sigma(x)}{n\sigma(x)}=\frac sn.
\]
The expected number of bad vertices is at most $n/(1000d)+ds/2\le n/(500d)$. By Markov's inequality, the probability of more than $n/d$ bad vertices is at most $1/500$.

Delete all edges at the bad vertices and merge parallel edges to form $F$. On the two good events, deleting the bad vertices from an independent set of $F$ leaves a set with no draw inside, hence with fewer than $\beta n$ vertices. This proves the $\mathsf{NO}$ bound for exact draws. In the $\mathsf{YES}$ case the copies of the states of the set in Lemma~\ref{lem:pairdirect} never receive a draw inside, and deleting edges keeps this property.

\paragraph{Polynomial time for every random tape.} List the at most $n^2$ supported ordered outcomes of one draw. For $j=\lceil\log_2(100Mn^2)\rceil$, round each probability down to a multiple of $2^{-j}$ and assign the remaining mass to a supported outcome. Each draw then uses exactly $j$ fair bits, and the total variation distance for all draws is at most $Mn^22^{-j}\le1/100$. No new pair enters the support, so the $\mathsf{YES}$ bound is kept. The $\mathsf{NO}$ error is at most $1/100+1/500+1/100<1/12$. For fixed $d$ and alphabet size $t$, the number of copies is polynomial in the input size. The rational distribution is computed by enumerating the pairs of edges at each vertex of $U$ and the $3^t$ possible pairs of bit strings, with polynomial bit lengths. No rejection sampling is needed.
\end{proof}

\paragraph{Exact regularity.}

\begin{lemma}\label{lem:psicomplete}
From an $n$-vertex graph $F$ of maximum degree at most $d-1$ one can construct in $O(d^2n)$ time a simple $d$-regular graph $H$ with at most $4dn$ vertices such that
\begin{equation}\label{eq:psiregular}
d\,\alpha(F)\le\operatorname{mim}(H)\le d\,\alpha(F)+n.
\end{equation}
\end{lemma}

\begin{proof}
Add a private leaf $v'$ and the edge $v-v'$ at each $v\in V(F)$, obtaining $P$. Then $\operatorname{mim}(P)=\alpha(F)$: private edges at pairwise nonadjacent vertices give the lower bound, and choosing one original endpoint of each edge of an induced matching gives distinct pairwise nonadjacent vertices.

Take $d$ disjoint copies of $P$. For each $x\in V(P)$ introduce a set $W_x$ of $d-\deg_P(x)$ new vertices, and join each of them to all $d$ copies of $x$ and to no other vertex. This fills each degree deficit exactly. All new vertices have degree $d$, the graph is simple, and it has at most $2dn+2dn$ vertices. There are no edges directly between distinct copies, so the same private edges can be selected in every copy, which proves the lower bound.

For the upper bound, let $J$ be an induced matching of $H$. Assign each edge of $J$ that touches an original vertex to one such endpoint. Within each copy, the assigned endpoints are distinct and pairwise nonadjacent in $F$, including those assigned from edges at new vertices. Hence at most $d\,\alpha(F)$ edges are assigned. Each remaining edge joins a copy of a leaf $v'$ to $W_{v'}$. For each $v'$ these edges form a complete bipartite graph, so at most one of them is selected, and the $n$ leaves give at most $n$ further edges.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:psihard}]
Compose Lemmas~\ref{lem:conflictsdirect} and~\ref{lem:psicomplete}. On every $\mathsf{YES}$ run, $\operatorname{mim}(H)\ge d(q-1/d)n=Y$. With probability at least $11/12$ on a $\mathsf{NO}$ input,
\[
\operatorname{mim}(H)<d(\beta+1/d)n+n=Bn=Z.
\]
To compare the thresholds with $D=2d-2$, note that $\log D>w+2/3$, since $\log(2-2/d)>2/3$. Also
\[
\frac{2w^2}d\Bigl(1+\frac2{3w}\Bigr)^2\le\frac{2(\log d+2/3)^2}d<\frac1{20}
\]
by evaluation at $d=4096$ and monotonicity. Since $B\le2\mathrm e w+6$,
\[
\Bigl(1-\frac{2w}d\Bigr)\frac{\log^2D}{w^2}>1+\frac{4/3-1/20}w>1+\frac3{\mathrm e w}\ge\frac B{2\mathrm e w}.
\]
Consequently
\begin{equation}\label{eq:psigap}
\frac YZ=\frac{d-2w}{2wB}>\frac d{4\mathrm e\log^2D}>\frac{D^2+1}{8\mathrm e(D+1)\log^2D}=k_0\Psi(D),
\end{equation}
where the last inequality uses $(D^2+1)/(D+1)<D<2d$. This factor exceeds one for every $d\ge4096$, since $(D-1)/(8\mathrm e\log^2D)>1$ at $D=8190$ and increases with $D$.

Accept only a verified induced matching with more than $Z$ edges. On a $\mathsf{YES}$ input every successful approximation passes by~\eqref{eq:psigap}, so acceptance has probability at least $2/3$ with fresh randomness of the algorithm. On a $\mathsf{NO}$ input acceptance is possible only when the reduction fails, which has probability at most $1/12$. Under the Unique Games Conjecture this gives $\mathrm{NP}\subseteq\mathrm{BPP}$. In particular SAT has a bounded-error decision procedure. For a formula with $p\ge1$ variables, amplify each decision to error at most $1/(3p)$ and fix the variables one by one, testing whether setting the next variable to zero keeps the formula satisfiable. Verify the final assignment before accepting. Unsatisfiable formulas are always rejected, and a satisfiable formula is accepted with probability at least $2/3$ by the union bound. Hence $\mathrm{NP}=\mathrm{RP}$.
\end{proof}

\begin{corollary}\label{cor:factor}
For every fixed $d\ge4096$, MIM on simple $d$-regular graphs is UG-hard under randomized polynomial-time reductions within $d/(4\mathrm e\log^2D)$, and hence within $d/(13\log^2d)$.
\end{corollary}

\begin{proof}
The proof of Theorem~\ref{thm:psihard} gives $Y/Z>d/(4\mathrm e\log^2D)$ in~\eqref{eq:psigap}, and its acceptance test works for every factor below $Y/Z$. Since $\log D<\log d+\log2\le\frac{13}{12}\log d$ for $d\ge4096$ and $4\mathrm e\cdot\frac{169}{144}<13$, we have $d/(4\mathrm e\log^2D)>d/(13\log^2d)$.
\end{proof}

\subsection{Hardness on the class recognized by the algorithm}\label{sec:jointhard}
We prove Theorem~\ref{thm:joint}(2). The graph has two kinds of original vertices. Vertices of the first kind carry the Unique Games test and are grouped into cliques, which give a known upper bound. Vertices of the second kind give a visible induced matching after the construction of Lemma~\ref{lem:psicomplete}. Their neighbors are random, so that in the $\mathsf{NO}$ case a solution cannot add this matching to a large solution of the first kind.

\paragraph{A bound for fractional sets.} Use the Unique Games problem and the pair test of Section~\ref{sec:psihard} with a bias $0<q<1/2$, and let $r=q/(1-q)$ and $p=1-r$. The bits $X_i$ and $Y_i$ have correlation $-r$ and are never both $1$.

\begin{lemma}\label{lem:jointprofile}
For every fixed $q\in(0,1/2)$ and $\varepsilon>0$ there is $\gamma>0$, independent of the alphabet size, such that in the $\mathsf{NO}$ case every $f:\Omega\to[0,1]$ with $s=\mathbb E_\sigma f>0$ satisfies
\begin{equation}\label{eq:moment}
\operatorname{pr}(f):=\mathbb E[f(A)f(A')]\ge(\mathbb E_\sigma f^p)^{2/p}-\varepsilon\ge s^2\exp\bigl(-c_q\,I(f)\bigr)-\varepsilon,
\end{equation}
where $c_q=2q/(1-2q)$, $I(f)=\mathbb E_\sigma[f\log(f/s)]/s$ and $0\log0=0$.
\end{lemma}

\begin{proof}
Use $f_v$, $h_u$ and the identity $\operatorname{pr}(f)=\mathbb E_u\mathbb E[h_u(X)h_u(Y)]$ of the proof of Lemma~\ref{lem:pairdirect}. Apply Lemma~\ref{lem:lowinf} with error $\varepsilon/2$ to each $h_u$. With its $\theta$ and $\tau$, the decoding argument of Lemma~\ref{lem:pairdirect}, which uses only the smoothed influences, makes the fraction of exceptional vertices of $U$ less than $\varepsilon/2$ for small $\gamma$. By the convexity of $a\mapsto a^{2/p}$ and then the concavity of $a\mapsto a^p$,
\[
\operatorname{pr}(f)\ge\mathbb E_u\bigl(\mathbb E_Xh_u(X)^p\bigr)^{2/p}-\varepsilon\ge\bigl(\mathbb E_{u,X}h_u(X)^p\bigr)^{2/p}-\varepsilon\ge(\mathbb E_\sigma f^p)^{2/p}-\varepsilon.
\]
Under the probability measure $\nu=f\sigma/s$, Jensen's inequality gives
\[
\mathbb E_\sigma f^p=s^p\,\mathbb E_\nu\exp\bigl(-(1-p)\log(f/s)\bigr)\ge s^p\exp\bigl(-(1-p)\,I(f)\bigr),
\]
where the logarithm is taken only where $f>0$. Since $2(1-p)/p=c_q$, this proves the claim.
\end{proof}

\paragraph{The construction.} Fix $d\ge\lceil\mathrm e^{64}\rceil$ and let
\begin{equation}\label{eq:jointpar}
w=\lfloor\log d\rfloor,\quad B=\lfloor\mathrm e w\rfloor-2,\quad q=\frac1w,\quad\beta=\frac Bd,\quad\chi=\frac{8w}{5d},\quad\varepsilon=d^{-3}.
\end{equation}
These numbers do not depend on the input. Take $\gamma\le1/d$ small enough for Lemma~\ref{lem:jointprofile}. Let $L=|V|w^t$, and let $n$ be the least multiple of $10dwL$ that is at least $10^9d^4L^6$. All counts below are integers.

\emph{State vertices and permanent cliques.} For each $v\in V$ and each word $a\in[w]^t$, form a clique with $w$ vertices, whose vertex $j$ represents the state $(v,x)$ with $x_i=1$ exactly when $a_i=j$. Repeat this collection $n/(wL)$ times. There are $n$ such state vertices, and the number of those that represent a state $(v,x)$ is
\[
\frac n{wL}\cdot w(w-1)^{t-|x|}=n\sigma(v,x),
\]
where $|x|$ is the number of ones of $x$. The edges of these cliques are \emph{permanent}.

\emph{Random edges and auxiliary vertices.} Draw $M=(1-2/w)dn/2$ independent test pairs, replace each of the two states independently by a uniform vertex that represents it, and add the resulting edges. Add $\chi n$ \emph{auxiliary} vertices, with no edges among them. Each makes $d-3$ independent uniform choices among the $n$ state vertices, with repetition, and is joined to them. These choices are independent of the test pairs.

\emph{Deletion rule.} Count repeated edges with multiplicity and loops twice. Mark every state vertex with a loop or with degree larger than $d-3$. Remove loops and merge repeated edges, keeping all permanent edges. In the resulting simple graph also mark every state vertex that lies in a triangle not contained in one permanent clique. Delete every edge that is not permanent and has a marked endpoint, and call the resulting graph $F$. Then $\Delta(F)\le d-3$, every triangle of $F$ lies in a permanent clique, all permanent cliques remain, and all vertices remain.

\begin{lemma}\label{lem:jointrecog}
Apply Lemma~\ref{lem:psicomplete} to $F$ and let $H$ be the result. Then $H\in\mathcal C_d$ for every random tape.
\end{lemma}

\begin{proof}
Let $N=(1+\chi)n$ be the number of vertices of $F$. In the construction of Lemma~\ref{lem:psicomplete}, every set $W_x$ has at least two vertices, since $\Delta(F)\le d-3$, and its vertices have the $d$ copies of $x$ as their common neighbors. These neighborhoods are disjoint for different $x$. Copies of different vertices have different neighbors in these sets, two copies of the same vertex have different neighbors in their own copies, and a copy has neighbors among the new vertices while a new vertex has none. Hence the sets $W_x$ are exactly the classes with at least two vertices, $h=2N$, and $W$ is independent.

Removing them leaves $d$ disjoint copies of $F$ with private leaves. Up to the choice in components with two vertices, which only concerns isolated vertices of $F$, the centers are the copies of the vertices of $F$, so $G'[X]$ consists of $d$ copies of $F$. Since $w\ge64$, the edges that lie in triangles are exactly the edges of the permanent cliques, so $a=dn/w$, and $X_0$ consists of the copies of the auxiliary vertices, so $|X_0|=d\chi n$ and $X_0$ is independent. Hence
\[
\frac{U_{\mathrm{str}}}{|X_0|}=\frac{5d}{8w^2}+1+\frac2d+\frac5{4w}<0.63\,\frac d{w^2}<\frac{38}{25}\cdot\frac d{\ell^2}=t_d^+.
\]
For the first inequality use $d\ge\mathrm e^w$, $w\ge64$ and the monotonicity of $w^2\mathrm e^{-w}$. For the second use $\ell\le(w+3)/\log2$ and $(38/25)\log^22\,(64/67)^2>0.66$. So~\eqref{eq:jointclass} holds without any promise on the Unique Games instance.
\end{proof}

\begin{lemma}\label{lem:jointentropy}
In the $\mathsf{NO}$ case, with probability at least $99/100$ in the exact sampling model, every set of $\beta n$ vertices contains a random edge or a loop, even when the permanent edges are ignored.
\end{lemma}

\begin{proof}
Fix a set of $\beta n$ vertices, of which $\zeta\beta n$ are auxiliary, so that it has $sn$ state vertices with $s=\beta(1-\zeta)$. Then
\[
0\le\zeta\le\frac\chi\beta<0.61,\qquad s>0.39\beta,\qquad c_q=\frac2{w-2},
\]
since $B>\mathrm e w-3$ and $w\ge64$. Let $f(z)$ be the fraction of the vertices representing a state $z$ that lie in the set, so that $\mathbb E_\sigma f=s$. For fixed $\zeta$ and $f$, the number of choices of the state vertices is at most
\[
\prod_z\binom{n\sigma(z)}{n\sigma(z)f(z)}\le\exp\bigl(n\,\mathbb E_\sigma H_2(f)\bigr)\le\exp\bigl(ns\,[\log(\mathrm e/s)-I(f)]\bigr),
\]
where $H_2(u)=-u\log u-(1-u)\log(1-u)\le u\log(\mathrm e/u)$. The number of choices of the auxiliary vertices is at most $\exp(ns\,g(\zeta))$, where $g(0)=0$ and
\[
g(\zeta)=\frac\zeta{1-\zeta}\log\frac{\mathrm e\chi}{\beta\zeta}\qquad(\zeta>0).
\]
For a fixed set, the probability that no test pair gives an edge inside it is at most $\exp(-M\operatorname{pr}(f))$. The probability that no choice of its auxiliary vertices falls into its state vertices is at most $(1-s)^{(d-3)\zeta\beta n}\le\exp(-ns(d-3)\zeta\beta)$. By~\eqref{eq:moment}, with $\Lambda=Ms/n$, the logarithm of the union bound for these $\zeta$ and $f$, divided by $ns$, is at most
\[
\log\frac{\mathrm e}s-I(f)-\Lambda\exp\bigl(-c_qI(f)\bigr)+g(\zeta)-(d-3)\zeta\beta+\frac{M\varepsilon}{ns}.
\]
For every real $u$, $-u-\Lambda\mathrm e^{-c_qu}\le-(1+\log(\Lambda c_q))/c_q$, by differentiation, and $\Lambda c_q=(B/w)(1-\zeta)$. Since $\log d<w+1$, the last display is at most
\begin{equation}\label{eq:jointexp}
w+2-\log B-\frac{w-2}2\Bigl(1+\log\frac Bw\Bigr)-\frac w2\log(1-\zeta)+g(\zeta)-(d-3)\zeta\beta+\frac1{2d^2s}.
\end{equation}
From $B>\mathrm e w-3$ and $\log(1-u)\ge-u/(1-u)$ we get $\log(B/w)>1-1.2/w$, so the sum of the first three terms of~\eqref{eq:jointexp} is at most $4.6-\log B<-0.53$, since $B\ge171$. Also
\[
-\frac w2\log(1-\zeta)\le\frac{w\zeta}{2(1-\zeta)}<1.29\,w\zeta,\qquad(d-3)\beta>2.6\,w.
\]
For $\zeta=0$ the terms with $\zeta$ vanish. For $0<\zeta\le1/16$, $g(\zeta)\le(1+\log16)/15<0.252$. For $\zeta>1/16$, $g(\zeta)\le1/(1-\zeta)<2.57$, since $\zeta\log(\mathrm e/\zeta)\le1$, while the two terms with $w\zeta$ add up to at most $-1.3w/16$. As $1/(2d^2s)<0.001$, in all cases~\eqref{eq:jointexp} is less than $-1/5$.

There are at most $(n+1)^{|\Omega|+1}$ choices of $\zeta$ and $f$. Since $s>0.39\beta>1/d$, the total probability is at most $(n+1)^{|\Omega|+1}\exp(-n/(5d))<1/100$, by $|\Omega|\le L$, $\log(n+1)\le2\sqrt n$ and the lower bound on $n$.
\end{proof}

\begin{lemma}\label{lem:jointdel}
In the exact sampling model, at most $n/(2d)$ state vertices are marked with probability at least $1-1/500$.
\end{lemma}

\begin{proof}
Each state of a test pair is replaced by a uniform state vertex, since a state $z$ has $n\sigma(z)$ vertices. For a fixed state vertex let $\deg_0$ be its degree from the random choices before the deletions, counting loops twice. Its mean is $\nu=(1-2/w)d+\chi(d-3)\le(1-2/w)d+8w/5$, and $\deg_0/2$ is a sum of independent variables in $[0,1]$, with each test pair as one variable. The permanent degree is $w-1$. Since $d\ge\mathrm e^w$ and $w\ge64$, we have $d-w-2\ge\nu+d/w$ and $d/w\le\nu\le d$, and the multiplicative Chernoff bound with relative deviation $d/(w\nu)$ gives
\[
\Pr[\deg_0>d-w-2]\le\exp\Bigl(-\frac d{6w^2}\Bigr)<\frac1{10^4d},
\]
since $d/(6\log^2d)>\log(10^4d)$ at $d=\mathrm e^{64}$ and the ratio of the two sides increases with $d$.

A test pair gives a loop with probability at most $L/n$, since $\sigma(z)\ge1/L$ for every $z$, so the expected number of loops is at most $dL/2$. For two distinct state vertices, the probability that one test pair gives the edge between them is at most $2L^2/n^2$, and a choice of an auxiliary vertex falls on a fixed state vertex with probability $1/n$. So $j$ prescribed edges that are not permanent all occur with probability at most $(L^2d/n)^j$: assign different draws to different edges and sum over the assignments, using that each pair of state vertices contributes at most $2ML^2/n^2\le L^2d/n$ and each auxiliary incidence at most $(d-3)/n$. There are no edges between auxiliary vertices.

A triangle not contained in a permanent clique has at most one permanent edge. Since $F$ has at most $2n$ vertices, there are at most $wn^2$ possible triangles with one permanent edge and at most $8n^3$ with none, so the expected number of such triangles is at most $w(L^2d)^2+8(L^2d)^3\le9(L^2d)^3$. Every triangle marks at most three vertices. Hence the expected number of marked vertices is at most
\[
\frac n{10^4d}+\frac{dL}2+27(L^2d)^3\le\frac n{1000d},
\]
by the lower bound on $n$, and Markov's inequality proves the claim.
\end{proof}

\paragraph{A fixed number of random bits.} There are $N_0=M+(d-3)\chi n$ independent draws, each with a rational distribution on at most $n^2$ ordered outcomes, which can be listed for fixed $d$ and $t$. Let $j=\lceil\log_2(100N_0n^2)\rceil$, round each probability down to a multiple of $2^{-j}$ and give the remaining mass to one outcome in the support. Each draw then uses exactly $j$ random bits and has total variation distance at most $n^22^{-j}$ from its distribution, so coupling the draws one at a time changes the probability of any event by at most $1/100$. The support of the test pairs does not change. The counts, the distributions and the sampling tables have polynomial bit length, $L$ is linear in $|V|$, and $n$ is polynomial in $|V|$ for fixed $d$ and $t$. So the whole reduction, including the listing of triangles, takes polynomial time on every random tape.

\begin{proof}[Proof of Theorem~\ref{thm:joint}(2)]
On a $\mathsf{YES}$ instance, choose the state vertices whose $v$ lies in $V_0$ and whose bit at the label of $v$ is $1$, as in Lemma~\ref{lem:pairdirect}. This chooses one vertex in each clique over a vertex of $V_0$, no test pair joins two chosen vertices, and no auxiliary vertex is chosen. So $\alpha(F)\ge(1-1/d)n/w$ on every random tape.

On a $\mathsf{NO}$ instance, remove the marked vertices from an independent set of $F$. The rest contains no random edge and no loop, since repeated edges were merged and only edges at marked vertices were deleted. By Lemmas~\ref{lem:jointentropy} and~\ref{lem:jointdel} and the sampling error, $\alpha(F)<(\beta+1/(2d))n$ except with probability at most $1/100+1/500+1/100<1/12$. Lemma~\ref{lem:psicomplete}, applied to the $(1+\chi)n$ vertices of $F$, gives the thresholds
\[
\mathsf{YES}:\ \operatorname{mim}(H)\ge Y=\frac{(d-1)n}w,\qquad\mathsf{NO}:\ \operatorname{mim}(H)<Z=\Bigl(B+\frac32+\chi\Bigr)n,
\]
the second with probability at least $11/12$. Since $\chi+\mathrm e w/d<1/2$, we have $B+3/2+\chi\le\mathrm e w-1/2+\chi<\mathrm e w(1-1/d)$, so
\begin{equation}\label{eq:jointgap}
\frac YZ=\frac{d-1}{w(B+3/2+\chi)}>\frac d{\mathrm e w^2}\ge\frac d{\mathrm e\log^2d}=R_d^-.
\end{equation}
Lemma~\ref{lem:jointrecog} puts every output in $\mathcal C_d$. The decision argument in the proof of Theorem~\ref{thm:psihard}, with more than $Z$ edges as the acceptance condition, completes the proof.
\end{proof}

Since $B>\mathrm e w-3$ and $\mathrm e-3/(2w)>2.5$, the margins satisfy
\[
R_d^-<\frac YZ<0.4\,\frac d{w^2}<0.66\,\frac d{w^2}<t_d^+<R_d^+,
\]
and the algorithm of Theorem~\ref{thm:joint}(1) reaches $R_d^+$ on every output of the reduction.

\begin{corollary}\label{cor:all4096}
For every fixed $d\ge4096$, approximating MIM on simple $d$-regular graphs within $d/(\mathrm e\log^2d)$ is UG-hard under randomized polynomial-time reductions.
\end{corollary}

\begin{proof}
Omit the permanent cliques and the auxiliary vertices, and use the rational numbers
\[
w=\frac{\lfloor100\log d\rfloor}{100},\quad B=\frac{\lfloor100(\mathrm e w-1.2)\rfloor}{100},\quad q=\frac1w,\quad\beta=\frac Bd,\quad\varepsilon=d^{-3}.
\]
Then $w\ge8.31$ and $\mathrm e w-1.21<B\le\mathrm e w-1.2$. Choose $\gamma$ as before, use $n\sigma(z)$ vertices for each state $z$ and $M=(1-3/(2w))dn/2$ test pairs, and let $n$ be at least $10^9d^4(|\Omega|+1)^2$ and a multiple of a common denominator that makes all counts, $M$ and $\beta n$ integers; such a multiple is polynomial for fixed $d$ and $t$. Mark every vertex with a loop or with degree at least $d$, counting multiplicities, delete all edges at marked vertices and merge repeated edges. The resulting simple graph $F$ has maximum degree at most $d-1$.

For a $\mathsf{NO}$ instance use the count in the proof of Lemma~\ref{lem:jointentropy} with $\zeta=0$, $s=\beta$, $\Lambda=M\beta/n$ and $c_q=2/(w-2)$. Here $\Lambda c_q=(1-3/(2w))B/(w-2)>\mathrm e$, because $B/\mathrm e>w-0.45$ and $(1-3/(2w))(w-0.45)>w-2$. For each $f$, the logarithm of the union bound divided by $n\beta$ is at most
\[
1+\log\frac dB-\frac{1+\log(\Lambda c_q)}{c_q}+\frac1{2d^2\beta}<3.01-\log B+0.001<-0.03,
\]
using $\log d<w+0.01$ and $B\ge21.37$. Summing over at most $(n+1)^{|\Omega|}$ functions $f$ gives a failure probability below $1/100$, by the lower bound on $n$.

The mean degree before the deletions is $\nu=(1-3/(2w))d$, and the Chernoff bound for half the degree gives $\Pr[\deg\ge d]\le\exp(-3d/(8w^2))<1/(10^4d)$, since $3d/(8\log^2d)>\log(10^4d)$ at $d=4096$ and the ratio increases with $d$. A test pair gives a loop with probability at most $|\Omega|/n$, so the expected number of loops is at most $d|\Omega|/2\le n/(10^4d)$. So more than $n/(10d)$ vertices are marked with probability at most $1/500$, by Markov's inequality. Sampling with a fixed number of random bits, with $N_0=M$, adds at most $1/100$ to the failure probability.

The set of Lemma~\ref{lem:pairdirect} gives $\alpha(F)\ge(1-1/d)n/w$ on every tape, and on $\mathsf{NO}$ instances $\alpha(F)<(\beta+1/(10d))n$ with probability at least $11/12$. Lemma~\ref{lem:psicomplete} gives the thresholds $Y=(d-1)n/w$ and $Z=(B+1.1)n$. Since $\mathrm e w/d<0.1$, we have $B+1.1\le\mathrm e w-0.1<\mathrm e w(1-1/d)$, so again $Y/Z>d/(\mathrm e w^2)\ge d/(\mathrm e\log^2d)$, and the decision argument applies.
\end{proof}

\paragraph{Scope of the coefficient.} For $0<k'\le1/(2\mathrm e)$ we have $k'\Psi(D)<d/(\mathrm e\log^2d)$, since $D>d$ and $(D^2+1)/(D+1)<2d$. So Corollary~\ref{cor:all4096} also shows that approximating MIM within $k'\Psi(D)$ on all $d$-regular graphs is UG-hard for every fixed $d\ge4096$.

\subsection{Nearly matching factors on a smaller class}\label{sec:near}
Let $S_d=\Psi(D)/(2\mathrm e)$ and $w=\lfloor\log d\rfloor$, and let $t$ be a rational number with $(1-1/(4w))S_d\le t\le S_d$; for example, $t=R_*/2$ with $R_*$ from Section~\ref{sec:joint}. Let $\mathcal C^\circ_d$ be the class of the $d$-regular graphs that pass steps~1 to~3 of the class test of Section~\ref{sec:joint} and satisfy $U_{\mathrm{str}}\le t\,|X_0|$. Since $\ell<1.6\log D$, we have $t\le S_d<d/(\mathrm e\log^2D)<38b/25$, so $\mathcal C^\circ_d\subseteq\mathcal C_d$.

\begin{theorem}\label{thm:near}
\begin{enumerate}
\item For every $d\ge4096$, the algorithm of Theorem~\ref{thm:joint}(1) returns, for every $G\in\mathcal C^\circ_d$, an induced matching with at least $\operatorname{mim}(G)/S_d$ edges.
\item For every fixed $d\ge\lceil\mathrm e^{64}\rceil$, approximating MIM within $(1-2/w)S_d$ is UG-hard on $\mathcal C^\circ_d$.
\end{enumerate}
So, on $\mathcal C^\circ_d$, the factor $S_d=\Psi(D)/(2\mathrm e)$ is reached in polynomial time, while under the Unique Games Conjecture and $\mathrm{NP}\ne\mathrm{RP}$ no polynomial-time algorithm reaches $(1-2/w)S_d$ with probability at least $2/3$ on every graph of $\mathcal C^\circ_d$.
\end{theorem}

\paragraph{The construction.} Fix $d\ge\lceil\mathrm e^{64}\rceil$, so that $w\ge64$. Use the construction of Section~\ref{sec:jointhard} with $q=1/w$, $\varepsilon=d^{-3}$ and the same $n$, but with
\[
g=\Bigl\lceil\frac d{w(t-2)}\Bigr\rceil,\qquad\chi=\frac gd,\qquad\beta=\frac{g+1}d.
\]
So there are $gn/d$ auxiliary vertices. Since $(1-1/(4w))S_d\le t\le S_d<d/(\mathrm e\log^2D)$, $S_d>(2d-3)/(2\mathrm e\log^2D)$ and $\log D<w+1.7$, we have
\[
\mathrm e w<\frac{\mathrm e\log^2D}w<g\le3w,
\]
and hence $1+\log g\le w/10$.

\begin{lemma}\label{lem:nearrecog}
Every output $H$ of this construction lies in $\mathcal C^\circ_d$.
\end{lemma}

\begin{proof}
As in the proof of Lemma~\ref{lem:jointrecog}, steps~1 to~3 pass, with $a=dn/w$, $|X_0|=gn$ and $h=2(1+g/d)n$. Since $d/(wg)\le t-2$,
\[
\frac{U_{\mathrm{str}}}{|X_0|}=\frac d{wg}+1+\frac2g+\frac2d\le t-1+\frac2g+\frac2d<t.\qedhere
\]
\end{proof}

\begin{lemma}\label{lem:nearentropy}
In the $\mathsf{NO}$ case, with probability at least $99/100$ in the exact sampling model, every set of $\beta n$ vertices contains a random edge or a loop, even when the permanent edges are ignored.
\end{lemma}

\begin{proof}
Fix a set with $A=a_0n/d$ auxiliary vertices and $sn$ state vertices, where $0\le a_0\le g$, and let $m_s=sd=g+1-a_0$; then $m_s\ge1$. Let $f$ be the fraction function of its state vertices, as in the proof of Lemma~\ref{lem:jointentropy}, so that $\mathbb E_\sigma f=s$. As there, the number of choices of the state vertices is at most $\exp(ns[\log(\mathrm e/s)-I(f)])$, the probability that no test pair gives an edge inside the set is at most $\exp(-M\operatorname{pr}(f))$, and the probability that no choice of its auxiliary vertices falls into its state vertices is at most $\exp(-s(d-3)A)$. The number of choices of the auxiliary vertices is at most $\binom{gn/d}A\le\exp((gn/d)H_2(a_0/g))$. Let $\Lambda=Ms/n=(1-2/w)m_s/2$, so that $\Lambda c_q=m_s/w$. By~\eqref{eq:moment}, $d/n$ times the logarithm of the union bound for these $A$ and $f$ is at most
\[
\Phi=m_s\Bigl[\log\frac{\mathrm ed}{m_s}-I(f)-\Lambda\mathrm e^{-c_qI(f)}-\Bigl(1-\frac3d\Bigr)a_0\Bigr]+gH_2\Bigl(\frac{a_0}g\Bigr)+\frac1{2d}.
\]
We show $\Phi<-1$, using $I(f)\ge0$, $\log d<w+1$, $H_2(x)=H_2(1-x)\le x\log(\mathrm e/x)$ and $1+\log g\le w/10$.

\emph{Case $m_s\ge w$.} Then $\Lambda c_q\ge1$, so the maximum of $-I-\Lambda\mathrm e^{-c_qI}$ over $I\ge0$ is $-(1+\log(m_s/w))/c_q$, and the bracket is at most $L(m_s)-(1-3/d)a_0$ with
\[
L(m)=\log\frac{\mathrm ed}m-\frac{w-2}2\Bigl(1+\log\frac mw\Bigr).
\]
For $a_0=0$, $m_s=g+1>\mathrm e w$ gives $L(g+1)<3-\log w<-1.15$. Since $L'(m)=-w/(2m)$ and $m_s\ge w$, increasing $a_0$ by $x$ changes the bracket by at most $(1/2-1+3/d)x\le-0.49x$. So the bracket is at most $-1.15-0.49a_0$. For $a_0\ge1$, $gH_2(a_0/g)\le a_0\log(\mathrm eg/a_0)\le0.1wa_0\le0.49a_0m_s$, and for $a_0<1$, $gH_2(a_0/g)\le1+\log g\le0.1m_s$. In both cases $\Phi\le-1.05m_s+1/(2d)<-1$.

\emph{Case $m_s<w$.} Then $\Lambda c_q<1$, so the maximum over $I\ge0$ is $-\Lambda\le0$. Also $a_0=g+1-m_s>(\mathrm e-1)w+1$, so $(1-3/d)a_0>1.71w$, and the bracket is less than $w+2-1.71w$. With $x=(m_s-1)/g$, we have $gH_2(a_0/g)=gH_2(x)\le(m_s-1)\log(\mathrm eg/(m_s-1))\le m_s(1+\log g)\le0.1wm_s$. So $\Phi<m_s(2-0.61w)+1/(2d)<-1$.

There are at most $(n+1)^{|\Omega|+1}$ choices of $A$ and $f$, and each contributes at most $\mathrm e^{-n/d}$, so the total probability is below $1/100$ by the lower bound on $n$.
\end{proof}

Lemma~\ref{lem:jointdel} also holds for this construction: the mean degree satisfies $\nu\le(1-2/w)d+g$, and $g\le3w$ keeps $d-w-2\ge\nu+d/w$; the rest of its proof uses only that there are at most $n$ auxiliary vertices, each with $d-3$ choices.

\begin{proof}[Proof of Theorem~\ref{thm:near}]
For part~(1), the proof of Theorem~\ref{thm:joint}(1) gives $\operatorname{mim}(G)\le U_{\mathrm{str}}\le t\,|X_0|\le S_d|X_0|$.

For part~(2), argue as in the proof of Theorem~\ref{thm:joint}(2), with Lemmas~\ref{lem:nearentropy} and~\ref{lem:jointdel}. This gives $\alpha(F)\ge(1-1/d)n/w$ on every $\mathsf{YES}$ run, and $\alpha(F)<(\beta+1/(2d))n$ with probability at least $11/12$ on a $\mathsf{NO}$ instance. Lemma~\ref{lem:psicomplete} then gives the thresholds
\[
Y=\frac{(d-1)n}w,\qquad Z=\Bigl(g+\frac52+\frac gd\Bigr)n.
\]
Since $g\le d/(w(t-2))+1$, and $w(t-2)(7/2+g/d)<3.51\,wS_d<1.3\,d/w$ by $S_d<d/(\mathrm e w^2)$,
\[
\frac YZ\ge\frac{d-1}{d/(t-2)+w(7/2+g/d)}\ge(t-2)\Bigl(1-\frac1d\Bigr)\Bigl(1-\frac{1.3}w\Bigr)\ge\Bigl(1-\frac{1.6}w\Bigr)S_d>\Bigl(1-\frac2w\Bigr)S_d,
\]
where we used $t-2\ge(1-0.26/w)S_d$, which holds since $S_d\ge200w$. Lemma~\ref{lem:nearrecog} puts every output in $\mathcal C^\circ_d$, and the decision argument in the proof of Theorem~\ref{thm:psihard} completes the proof.
\end{proof}

On the outputs of this reduction, $Y/Z<(d-1)/(wg)\le t-2$, so the factor $t$ reached by the algorithm on these outputs is larger than the gap.

\subsection{The low-influence estimate}\label{sec:lowinf}
The moment of $f$ in~\eqref{eq:moment} comes from the Gaussian reverse hypercontractivity of Borell~\cite{Borell1982} and the replacement argument of the invariance principle of Mossel, O'Donnell and Oleszkiewicz~\cite{MosselOdonnellOleszkiewicz2010}. The forms used here are proved below.

\begin{lemma}\label{lem:gauss}
Let $G$ and $G'$ be standard Gaussian vectors in $\mathbb R^t$ whose coordinate pairs are independent with correlation $-r$, where $0<r<1$. If $p=1-r$ and $F:\mathbb R^t\to[0,1]$ is continuous, then $\mathbb E[F(G)F(G')]\ge(\mathbb EF(G)^p)^{2/p}$.
\end{lemma}

\begin{proof}
First let $F$ be smooth, bounded away from $0$, and with bounded derivatives up to order two. Let $P_sg(x)=\mathbb Eg(x+\sqrt s\,G)$ and $F_a(x)=(P_{1-a}F^p(x))^{1/p}$. The heat equation gives
\[
\Bigl(\partial_a+\frac12\Delta\Bigr)F_a=\frac{1-p}{2F_a}|\nabla F_a|^2.
\]
For $0<a<1$, differentiate $\mathbb E[F_a(\sqrt a\,G)F_a(\sqrt a\,G')]$. Let $u$ and $v$ be the two values and $\nabla u$ and $\nabla v$ the gradients of $F_a$ at the two points. By Gaussian integration by parts, the derivative is the expectation of
\[
\frac r2\Bigl(\frac vu|\nabla u|^2+\frac uv|\nabla v|^2-2\nabla u\cdot\nabla v\Bigr)\ge0,
\]
where the mixed term comes from the cross covariance $-rI$. Comparing $a=0$ with $a=1$ proves the inequality. Gaussian smoothing, adding a small positive constant and bounded convergence remove the assumptions on $F$.
\end{proof}

\begin{lemma}\label{lem:lowinf}
For fixed $0<q<1/2$ and $\eta_0>0$, with $r=q/(1-q)$ and $p=1-r$, there are $\theta\in(0,1)$ and $\tau>0$ such that every $h:\{0,1\}^t\to[0,1]$ with $\max_i\operatorname{Inf}_i(T_\theta h)\le\tau$ satisfies
\[
\mathbb E[h(X)h(Y)]\ge(\mathbb Eh(X)^p)^{2/p}-\eta_0
\]
for the bit pairs of the test, uniformly in $t$.
\end{lemma}

\begin{proof}
Expand $h$ in the orthonormal products of the standardized bits $\xi_i=(X_i-q)/\sqrt{q(1-q)}$, with coefficients $\widehat h(S)$. Smoothing multiplies $\widehat h(S)$ by $\theta^{|S|}$, the influence of a coordinate is the sum of the squared coefficients of the sets that contain it, and $\sum_S\widehat h(S)^2\le1$. For $g=T_\theta h$, expanding the correlation in these products gives
\[
\bigl|\mathbb E[h(X)h(Y)]-\mathbb E[g(X)g(Y)]\bigr|\le\sup_{j\ge1}r^j(1-\theta^{2j}),
\]
which tends to $0$ as $\theta\to1$. Also $\mathbb Eg^p\ge\mathbb Eh^p$, by concavity and since smoothing keeps the marginal.

Fix $\theta$ close to $1$ and truncate $g$ at degree $m$. This gives a multilinear polynomial $P$ with squared error at most $\theta^{2(m+1)}$ and influences at most $\tau$. Let $C(x)=\max\{0,\min\{1,x\}\}$. Replacing $g$ by $C(P)$ changes the pair expectation by at most $2\theta^{m+1}$ and the $p$-th moment by at most $\theta^{p(m+1)}$, since $|x^p-y^p|\le|x-y|^p$ on $[0,1]$.

For fixed $m$, both quantities for $C(P)$ change arbitrarily little when the standardized coordinate pairs are replaced by Gaussian pairs with the same covariance. Approximate the bounded uniformly continuous functions $C(x)C(y)$ and $C(x)^p$ uniformly by smooth functions with bounded third derivatives, by convolution with a smooth probability density of compact support, and replace one coordinate pair at a time. Given the other coordinates, the two polynomial values are $A_0+\xi_iB_1$ and $A_0'+\xi_i'B_1'$, where $\xi_i'$ is the second standardized coordinate. The Taylor terms up to order two at $(A_0,A_0')$ agree in expectation, since the means and the covariance matrices agree, and the error is at most a constant times $\mathbb E(|B_1|^3+|B_1'|^3)$, by independence and the uniform third moment bounds for fixed $q$.

This error has a bound that does not depend on $t$. For every standardized variable $\zeta_0$ that occurs in one marginal during the replacement, there is a constant $K\ge1$, depending only on $q$, with $\mathbb E(a+\zeta_0b)^4\le(a^2+Kb^2)^2$; expand the fourth power and use $2|ab^3|\le a^2b^2+b^4$. For a multilinear polynomial $R_0=A_0+\zeta_0B_1$, conditioning and the triangle inequality in $L^2$ give $\|R_0\|_4^2\le\|A_0\|_4^2+K\|B_1\|_4^2$, and iterating gives $\|R_0\|_4^2\le\sum_SK^{|S|}\widehat{R_0}(S)^2$. Both $B_1$ and $B_1'$ have squared $L^2$ norm $I_i=\sum_{S\ni i}\widehat P(S)^2$ in their marginals, so the sum of the Taylor errors is at most a constant depending on $q$, $m$ and the smooth functions times
\[
\sum_iI_i^{3/2}\le\sqrt\tau\sum_iI_i\le m\sqrt\tau,
\]
which tends to $0$ with $\tau$.

Apply Lemma~\ref{lem:gauss} to $F=C\circ P$ on the Gaussian inputs and transfer both estimates back; the function $x\mapsto x^{2/p}$ is Lipschitz on $[0,1]$ with constant $2/p$. Choose $\theta$ first, then $m$, then the accuracy of the smooth approximations, and finally $\tau$, so that the total error is at most $\eta_0$. None of these choices depends on $t$.
\end{proof}

\section{Formal Verification in Lean 4}\label{sec:lean}
\begin{table}[tbp]
\centering
\small
\begin{tabular}{l>{\raggedright\arraybackslash}p{0.68\textwidth}}
Paper & Lean declaration \\
\hline
Theorem~\ref{thm:char} & \texttt{Maryam.reduction\_spec} \\
Theorem~\ref{thm:basic}(1) & \texttt{Maryam.F0\_isEDS} \\
Theorem~\ref{thm:basic}(2) & \texttt{Maryam.border\_weight} \\
Theorem~\ref{thm:basic}(3) & \texttt{Maryam.optimum\_borderless} \\
Theorem~\ref{thm:lower} & \texttt{Maryam.lower\_spec} \\
Theorem~\ref{thm:upper} & \texttt{Maryam.upper\_spec} \\
Theorem~\ref{thm:pay} & \texttt{Maryam.pay\_eq} \\
Lemma~\ref{lem:cost-regular} & \texttt{Maryam.cost\_eq\_reg}, \texttt{Maryam.cost\_packing\_reg}, \texttt{Maryam.dp\_le\_reg}, \texttt{Maryam.exists\_packing\_le\_reg} \\
Theorem~\ref{thm:regular} & \texttt{Maryam.regular\_main\_theorem} \\
Lemma~\ref{lem:line} & \texttt{Maryam.lineRel\_regular}, \texttt{Maryam.packing\_iff}, \texttt{Maryam.maximal\_iff}, \texttt{Maryam.pack\_lineRel} \\
Theorem~\ref{thm:induced} & \texttt{Maryam.induced\_matching\_main\_theorem} \\
Definition~\ref{def:guarantee} & \texttt{Maryam.EDSGuarantee} \\
Proposition~\ref{prop:guarantee} & \texttt{Maryam.eds\_guarantee} \\
Theorem~\ref{thm:approx} & \texttt{Maryam.EDSApprox}, \texttt{Maryam.exists\_maximal\_induced\_matching}, \texttt{Maryam.guarantee\_approx} \\
Theorem~\ref{thm:reduction} & \texttt{Maryam.ISReduction}, \texttt{Maryam.ISReductionRand} (hypotheses) \\
\cite{Trevisan2001}, \cite[Theorem~1.3]{BhangaleKhot2022} & \texttt{Maryam.TrevisanHardness}, \texttt{Maryam.BhangaleKhotHardness} (hypotheses) \\
\cite{AustrinKhotSafra2011} & \texttt{Maryam.AKSHardness} (hypothesis) \\
\cite{Gill1977}, \cite{BernsteinVazirani1997} & \texttt{Maryam.RPSubsetBQP} (hypothesis) \\
Theorem~\ref{thm:main}(1) & \texttt{Maryam.maximal\_ratio\_le\_two}, \texttt{Maryam.maximal\_ratio\_small} \\
Theorem~\ref{thm:main}(3) & \texttt{Maryam.mim\_hardness\_det}, \texttt{Maryam.mim\_hardness\_rand} \\
Theorem~\ref{thm:main} & \texttt{Maryam.mim\_hardness\_theorem} \\
Proposition~\ref{prop:ugc} & \texttt{Maryam.mim\_hardness\_ugc} \\
\end{tabular}
\caption{The statements of the paper and their Lean declarations.}\label{tab:lean}
\end{table}
The Lean~4 project \texttt{Maryam} formalizes Theorems~\ref{thm:char}, \ref{thm:basic}, \ref{thm:lower}, \ref{thm:upper}, \ref{thm:pay}, \ref{thm:regular} and~\ref{thm:induced}, Lemma~\ref{lem:line}, Proposition~\ref{prop:guarantee}, Theorem~\ref{thm:approx}, the main Theorem~\ref{thm:main} and Proposition~\ref{prop:ugc}~\cite{Vega2026Maryam}. The module \texttt{Semantics} defines the edges of the graph, the degree, the triangle graph with its edges and weights, the endpoints of an edge, the edge dominating sets and the set of endpoints of a set of edges. The module \texttt{Reduction} proves Theorem~\ref{thm:char}, the module \texttt{Cost} proves Theorems~\ref{thm:basic}, \ref{thm:lower}, \ref{thm:upper} and~\ref{thm:pay}, the module \texttt{Packing} defines neighborhoods, $2$-packings, maximal $2$-packings and $\rho$, the module \texttt{Regular} proves Lemma~\ref{lem:cost-regular} and Theorem~\ref{thm:regular}, the module \texttt{LineGraph} defines touching edges, induced matchings, $\operatorname{mim}$ and the line graph and proves Lemma~\ref{lem:line} and Theorem~\ref{thm:induced}, and the module \texttt{Main} defines the guarantees (Definition~\ref{def:guarantee}) as \texttt{EDSGuarantee} and the approximations of the minimum weight as \texttt{EDSApprox}, proves Proposition~\ref{prop:guarantee} and Theorem~\ref{thm:approx}, states Theorem~\ref{thm:reduction} and the theorems of Trevisan and of Bhangale and Khot as \texttt{ISReduction}, \texttt{TrevisanHardness} and \texttt{BhangaleKhotHardness}, and proves Theorem~\ref{thm:main} as \texttt{Maryam.mim\_hardness\_theorem}. The module \texttt{UGC} states Theorem~\ref{thm:reduction} for randomized algorithms as \texttt{ISReductionRand}, the theorem of Austrin, Khot and Safra, with the theorem of Ko, as \texttt{AKSHardness} and the inclusions $\mathrm{RP}\subseteq\mathrm{BPP}\subseteq\mathrm{BQP}$ as \texttt{RPSubsetBQP}, and proves Proposition~\ref{prop:ugc} as \texttt{Maryam.mim\_hardness\_ugc}. The module \texttt{Regular} also proves \texttt{regular\_corollary} and the module \texttt{Main} proves \texttt{regular\_asymptotic}, which combine Theorem~\ref{thm:regular}(3) with the bounds of Theorem~\ref{thm:main}(1) for the maximal $2$-packings of a $D$-regular graph. The theorem \texttt{Maryam.mim\_hardness\_theorem} is also published on Prove2.me~\cite{Vega2026Prove2Me}. Running times are not modelled in Lean: the polynomial running time of the construction in the proof of Theorem~\ref{thm:approx} is proved in Section~\ref{sec:hyp} and is not part of the Lean verification. \texttt{EDSApprox}~$d$~$r$ states that for every $d$-regular graph $G$ and every $M\ge0$ with $w(F_0)<M$ for $H_M(L(G))$ there is an edge dominating set of $H_M(L(G))$ of weight at most $r$ times the weight of every edge dominating set, and Theorem~\ref{thm:approx} is proved from a maximal induced matching of $G$. In part (3) of the Lean statement, $\mathrm{P}=\mathrm{NP}$ and $\mathrm{RP}=\mathrm{NP}$ are arbitrary propositions, the existence of polynomial-time $r$-approximations of MIM on $d$-regular graphs and of the maximum independent set problem on graphs of maximum degree at most $k$ are arbitrary predicates \texttt{MIMApprox} and \texttt{ISApprox}, and Theorem~\ref{thm:reduction}, with its construction and the bounds of its proof, and the theorems of Trevisan and of Bhangale and Khot are hypotheses; Theorem~\ref{thm:reduction} is proved in Section~\ref{sec:hyp} and is not formalized, and the results of Section~\ref{sec:edstomim} are proved there and are not formalized. In \texttt{Maryam.mim\_hardness\_ugc}, $\mathrm{RP}=\mathrm{NP}$ is the same proposition, the existence of randomized polynomial-time algorithms that return with probability at least $2/3$ an $r$-approximation of MIM on $d$-regular graphs and of the maximum independent set problem on graphs of maximum degree at most $k$ are arbitrary predicates \texttt{MIMApproxRand} and \texttt{ISApproxRand}, Theorem~\ref{thm:reduction} for such algorithms is the hypothesis \texttt{ISReductionRand}, the Unique Games Conjecture and $\mathrm{NP}\subseteq\mathrm{BQP}$ are arbitrary propositions \texttt{UGC} and \texttt{NPSubsetBQP}, the theorem of Austrin, Khot and Safra, with the theorem of Ko, is the hypothesis \texttt{AKSHardness}, which applies when \texttt{UGC} holds, and the inclusions $\mathrm{RP}\subseteq\mathrm{BPP}\subseteq\mathrm{BQP}$ are the hypothesis \texttt{RPSubsetBQP}, which says that \texttt{RPEqNP} gives \texttt{NPSubsetBQP}. Lean verifies the choice of $C$, $c_0$, $c_1$, $d_2$, $d_3$, $d_4$ and $k$ and the inequalities of the proofs of (3) and of Proposition~\ref{prop:ugc}. The structure \texttt{Regular} states that the graph has no loops, no two written edges on the same pair of vertices, and all degrees equal to $d>0$. Corollary~\ref{cor:decision} follows from the first part of \texttt{Maryam.mim\_hardness\_theorem} and is not stated separately in Lean. The modules contain no \texttt{sorry}. Table~\ref{tab:lean} lists the Lean declarations of the statements.

\texttt{Challenge.lean} contains the definitions and the proofs of the modules other than \texttt{UGC} together with the public statement \texttt{Maryam.Public.mim\_hardness\_theorem}, and \texttt{Solution.lean} proves the same statement from the modules.

\section{Conclusions}\label{sec:concl}
The paper characterizes the edge dominating sets of the triangle graph $H_M(G)$ by three conditions on their endpoints and bounds their weight from below and from above by the cost of independent sets of $G$. For $D$-regular graphs the minimum weight is $(n-\rho)/D$. For a $d$-regular graph $G$ with $D=2d-2$, the minimum weight for the line graph is $(|E|-\operatorname{mim}(G))/D$, a maximal induced matching gives in polynomial time an edge dominating set within the factor $\frac{D(D+1)}{D^2+1}$ of the minimum, and for every $c>0$ and all sufficiently large $d$ this factor is at most $2$ and at most $c\,D/\log^2D$. A reduction of the maximum independent set problem on graphs of maximum degree at most $k$ to MIM on $d$-regular graphs with $d\ge2k+1$ shows, with the theorems of Trevisan and of Bhangale and Khot, that approximating MIM on $d$-regular graphs within $d/2^{C\sqrt{\log d}}$ implies $\mathrm{P}=\mathrm{NP}$ and within $c_0\,d/\log^2d$ implies $\mathrm{RP}=\mathrm{NP}$. The second range also follows from the Unique Games Conjecture, proved by OpenAI, and the UG-hardness result of Austrin, Khot and Safra, also for randomized algorithms that return such an approximation with probability at least $2/3$. Since $\mathrm{RP}\subseteq\mathrm{BPP}\subseteq\mathrm{BQP}$, an approximation within the second range also implies $\mathrm{NP}\subseteq\mathrm{BQP}$. For $d\ge4096$ and $\Psi(D)=(D^2+1)/((D+1)\log^2D)$, a polynomial-time algorithm with at most $2n$ calls of a factor-$\sigma$ approximation of the minimum weighted edge dominating set problem returns an induced matching within the factor $193d^2/(144(2d-1))$ of the maximum on every input and within $9\Psi(D)$ under two coverage conditions. It also computes an upper bound on the maximum; when a polynomial-time test on this bound passes, the factor is below $\Psi(D)/(8\mathrm e)$, and with a further test it is below $\Psi(D)/\mathrm e$ on a polynomially recognizable class $\mathcal C_d$. For every fixed $d\ge4096$, approximating MIM within $\Psi(D)/(8\mathrm e)$, and hence within $d/(13\log^2d)$, is UG-hard under randomized reductions, and so is approximating it within $d/(\mathrm e\log^2d)$; for every fixed $d\ge\lceil\mathrm e^{64}\rceil$ this holds even on $\mathcal C_d$. On a smaller recognizable class, the factor $\Psi(D)/(2\mathrm e)$ is reached in polynomial time, while approximating MIM within $(1-2/\lfloor\log d\rfloor)\Psi(D)/(2\mathrm e)$ is UG-hard for every fixed $d\ge\lceil\mathrm e^{64}\rceil$. Computing, for the whole graph in randomized polynomial time, a fractional matching of low quadratic cost that carries a constant fraction of the maximum would imply $\mathrm{NP}=\mathrm{RP}$. Lean~4 verifies the results on the triangle graph, the minimum weight and the guarantee, the existence of the edge dominating set of the approximation without its running time, and the derivation of the two ranges and of $\mathrm{NP}\subseteq\mathrm{BQP}$, with the reduction, the cited results and the Unique Games Conjecture as hypotheses.

\subsection*{AI Provenance}
The author would like to thank Royce Ortiz for his support, which made it possible for the author to have access to the AI used in this work. The author used AI to assist in deriving the proofs, in writing the Lean 4 formalization, and in preparing this manuscript. After using AI, the author reviewed and edited the content as needed and takes full responsibility for the content of the publication.

\bibliographystyle{plain}
\bibliography{biblio}

\end{document}